\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=160mm,textheight=246mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{193F51}
\definecolor{lake}{HTML}{006561}
\usepackage[colorlinks=true,linkcolor=lake,citecolor=lake,urlcolor=lake]{hyperref}
\hypersetup{pdftitle={Sharp Bounds and Exact Recovery from Local Visit Counts in Closed-Walk Expansions of the Permanent},
 pdfauthor={Yusuke Watanabe},pdfsubject={Discrete moment bounds and exact recovery of the permanent}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\newcommand{\J}{\mathbf J}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\rise}[2]{(#1)^{\overline{#2}}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ee}{\mathrm e}
\newcommand{\src}[2]{\href{#1}{#2}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{15}{18}\selectfont\bfseries\color{ink}
Sharp Bounds and Exact Recovery from Local Visit Counts\\[3pt]
in Closed-Walk Expansions of the Permanent\par}
\vspace{12pt}
{\large Yusuke Watanabe\par}
\end{center}
\begin{abstract}
We compare two closed-walk expansions of the permanent of a nonnegative
$n\times n$ matrix. In both, the normalized permanent is the total
weight of collections that visit each vertex at most once. For each
length up to $n$ we observe joint marginals on every set of at most
$s$ vertices. We first maximize this weight separately at each length
over nonnegative measures on the original support with the prescribed
marginals. For the all-ones matrix and $s=\lfloor n/2\rfloor-1$,
the optimal upper bound divided by $n!$ has order
$n^{-3/4}\exp(2\sqrt n)$ for repeat indicators and $n^2$ for parity.
Full counts reduce the order to $n$ for even $n$. Redistributing
mass among double and triple visits gives sharp constants for parity
and full counts throughout the range $1\le\lfloor n/2\rfloor-s=o(\sqrt n)$.

When a single matrix generates all lengths, two-site marginals of
the all-ones matrix determine the permanent in the inverse determinant
expansion. One-site marginals can leave an exponential gap. Excluding
repeated copies of primitive walks gives a quotient of determinants
for which one-site marginals suffice on the same input. For arbitrary
nonnegative matrices the sharp worst-case threshold for parity is
$\lfloor n/2\rfloor$ in both expansions for $n\ge7$. For full counts
we determine the threshold except in the quotient at even $n\ge8$,
where the bounds differ by one site.
\end{abstract}

\section{Local information and the permanent}\label{sec:intro}
Consider a collection of closed walks of total length $k$. Pairing
visits at each vertex leaves one unpaired visit at each of the $o$
vertices visited an odd number of times. The number of pairs is
$(k-o)/2$, so every vertex is visited at most once if and only if
$o=k$. A vertex visited four times contributes two pairs but only
one repeated vertex. This distinction affects the best upper bound
on the weight of collections without repeats. With joint observations
limited to $s$ vertices, the parity of each count can give a much
sharper bound than the indicator of a repeat.

In both expansions below, the weight of collections without repeats
gives the permanent up to a known factor. Requiring a single matrix
to generate all lengths makes one or two sites sufficient for exact
recovery on the data of the all-ones matrix. In the worst case,
parity still requires $\lfloor n/2\rfloor$ sites for $n\ge7$.

\subsection{Expansion and observations}
Let $A$ be a nonnegative $n\times n$ matrix and fix a permutation
$\pi\in S_n$ for which $A_{i,\pi(i)}>0$ for every $i$.
Write $\J_n$ for the all-ones matrix. Factoring out the matching
weight $M=\prod_i A_{i,\pi(i)}$ gives $Z=\per A=M\per(I+D)$, where
$D_{ii}=0$ and $D_{ij}=A_{i,\pi(j)}/A_{i,\pi(i)}$ for $i\ne j$.
We use formal variables $x_i$ to mark visits and $z$ to mark total
length. With $X=\diag(x_1,\ldots,x_n)$ the two series are
\begin{equation}\label{eq:QR}
 F=\frac{1}{\det(I-zXD)},\qquad
 R=\frac{\det(I-z^2X^2D^{\circ 2})}{\det(I-zXD)} ,
\end{equation}
where $\circ 2$ means entrywise squaring.
For $Q\in\{F,R\}$ and $0\le k\le n$, write
$\mu_k(q)=[z^k x^q]Q$ for the mass of the nonnegative integer vector $q$ with
$|q|=\sum_iq_i=k$. The walk products in \eqref{eq:euler} will show
that both series have nonnegative coefficients and the same squarefree mass
\begin{equation}\label{eq:sq}
 c_k=\sum_{q_i\le1\ \forall i}\mu_k(q)=[z^k]\per(I+zD),\qquad
 Z=M\sum_{k=0}^n c_k .
\end{equation}
For a single-site observation $\phi$, set
$\phi_I(q)=(\phi(q_i))_{i\in I}$ and $\Omega_k=\supp\mu_k$.
The upper endpoint in degree $k$ is the finite linear program
\begin{equation}\label{eq:lp}
 \begin{aligned}
 u_{s,k}(\phi)&=\max_{\nu:\Omega_k\to[0,\infty)}
    \sum_{q\in\Omega_k\cap\{0,1\}^n}\nu(q)\\
 &\text{subject to}\quad
 \sum_{q:\phi_I(q)=a}\nu(q)=\sum_{q:\phi_I(q)=a}\mu_k(q)
 \quad (I\subseteq[n],\ |I|\le s,\ \text{all }a).
 \end{aligned}
\end{equation}
Here $s$ is a nonnegative integer and $I=\varnothing$ fixes the total
mass. Define $U_s^Q(\phi)=M\sum_{k=0}^n u_{s,k}(\phi)$ and
\[
 B_s^Q=U_s^Q(j\mapsto\ind_{\{j\ge2\}}),\qquad
 P_s^Q=U_s^Q(j\mapsto j\bmod 2),\qquad
 V_s^Q=U_s^Q(j\mapsto j).
\]
Table~\ref{tab:obs} illustrates the cost of the two ways of reducing
a count to one bit.
\begin{table}[ht]
\centering
\caption{Local data and the size of the optimal upper bound for $\J_n$,
the all-ones matrix, when $s=\lfloor n/2\rfloor-1$.}\label{tab:obs}
\begin{tabular}{@{}llcc@{}}
\toprule
& & \multicolumn{2}{c}{Upper endpoint divided by $n!$}\\
\cmidrule(l){3-4}
Endpoint & Observation at $i$ & Even $n$ & Odd $n$\\
\midrule
$B_s^Q$ & Repeat indicator $\ind_{\{q_i\ge2\}}$
 &\multicolumn{2}{c}{$\displaystyle\sim\frac{\exp(2\sqrt n-5/2)}{\sqrt{\pi}\,n^{3/4}}$}\\[4pt]
$P_s^Q$ & Parity $q_i\bmod 2$ & $\sim n^2/(6\ee)$ & $\sim 2n^2/(9\ee)$\\[2pt]
$V_s^Q$ & Visit count $q_i$ & $\sim n/\ee$ & $\sim n^2/(6\ee)$\\
\bottomrule
\end{tabular}
\end{table}

Minimization defines the lower endpoint. We focus on the upper one
because discarding the squarefree restriction in a nonnegative expansion
overestimates $Z$. The interval is useful when comparing expansions.
The true measures are feasible, and the feasible sets shrink with $s$.
In particular $Z\le V_s^Q\le\min(B_s^Q,P_s^Q)$.

A feasible measure in \eqref{eq:lp} may assign zero mass to a point of
$\Omega_k$. Theorems~\ref{thm:A}--\ref{thm:C} allow the measures in
different degrees to vary independently. Theorems~\ref{thm:D}
and~\ref{thm:E} require a single matrix to generate every degree.
Both models concern the information in the marginals. The bounds
imply no computational lower bound for algorithms given $A$.

\subsection{Main results}
Write
\[
 h=\lfloor n/2\rfloor,\qquad d=h-s,\qquad p=n-2h,\qquad
 g=n-2s-1=2d-1+p .
\]
All three observations determine $c_k$ for $k\le 2s+1$, and this threshold
is sharp for $s\ge2$ (Proposition~\ref{prop:threshold}).
Thus $d$ measures the shortfall in the number of observed vertices.
All logarithms are natural. In a fixed degree write
\[
 T=\#\{i:q_i\ge2\},\quad J=\sum_i\lfloor q_i/2\rfloor,\quad
 \langle f\rangle_k=\sum_q\mu_k(q)f(q).
\]

\begin{mainthm}[Parity and full counts]\label{thm:A}
Let $A=\J_n$, $Q=F$ or $R$, and $1\le d=o(n)$. Set
\[
 L_P=\frac{n^{2d}}{\ee\,3^d(2d)!}\left(1+\frac{p}{2d+1}\right),
 \qquad L_V=\frac{n^g}{\ee\,3^{\lfloor g/2\rfloor}g!}.
\]
Then
\begin{equation}\label{eq:A}
 \left|\log\frac{P_s^Q}{n!L_P}\right|+
 \left|\log\frac{V_s^Q}{n!L_V}\right|=O(d^2/n)+o(1).
\end{equation}
The same estimate holds when the optima are replaced by the explicit
upper bounds \eqref{eq:explicit}.
\end{mainthm}

The full-count bound uses only products of signs $(-1)^{q_i}$ and
such products multiplied by a single count $q_j$. One differentiation
of a marker supplies that count.
Both ratios in \eqref{eq:A} tend to one for
$d=o(\sqrt n)$. Throughout $1\le d=o(n)$ both log factors have leading
term $2d\log(n/d)$ when $d\to\infty$. At fixed $d$, full counts save a
factor asymptotic to $n/(6d)$ for even $n$. For odd $n$ the improvement
factor tends to $1+1/(2d+1)$.

\begin{mainthm}[Repeat indicators]\label{thm:B}
For $A=\J_n$ and either series, if $1\le d=o(n)$, then
\[
 \log(B_s^Q/n!)=(2+o(1))\sqrt{dn}.
\]
For each fixed $d\ge1$,
\begin{equation}\label{eq:B}
 \frac{B_s^Q}{n!}\sim
 \frac{2^d \ee^{-2-d/2} d^{d/2-1/4}}{2\sqrt\pi}\,
 n^{-d/2-1/4}\exp(2\sqrt{dn}).
\end{equation}
For fixed $d$ and sufficiently large $n$, in every degree with
$H=\lfloor k/2\rfloor>s$, the optima in \eqref{eq:lp} for the
repeat indicator and parity are respectively $\langle p_H(T)\rangle_k$
and $\langle p_H(J)\rangle_k$, where
$p_H(y)=\binom{H-y}{s}/\binom Hs$.
\end{mainthm}

Consequently, for sequences $0\le s\le h$ the factors for parity and
full counts are polynomially bounded exactly when $d=O(1)$.
Indeed, on a subsequence where $d$ diverges one can first replace $d$
by $\min(d,\lfloor\sqrt n\rfloor)$, since decreasing $d$ can only
decrease the upper endpoints.
Repeat indicators require $d=0$ eventually. For positive matrices whose
row entries have bounded ratios after scaling, the upper powers of $n$
for fixed $d$ in Theorem~\ref{thm:A} still hold
(Proposition~\ref{prop:bounded}).

\begin{mainthm}[Effect of the quotient]\label{thm:C}
For every $A,\pi,s$ and each observation, the feasible interval for $R$
is contained in that for $F$, even degree by degree. For $n=2m$, take
$m$ diagonal $2\times2$ all-ones blocks, all remaining entries
$\eta\in[0,c/n^2]$ with $c$ fixed, and $\pi$ the identity.
If $s=o(n)$ and $U$ denotes any of $B_s,P_s,V_s$, then
\[
 1\le U^R/Z\le\exp(O_c(n^4\eta^2)),\qquad U^F/Z=2^{m+o(m)}.
\]
For $\J_n$ and $s=o(n)$, $\log(U^Q/Z)=(1+o(1))n$
for both series.
\end{mainthm}

For example, $\eta=n^{-3}$ gives a positive matrix and a factor
$1+O(n^{-2})$ for $R$ even before imposing any local marginal.

\subsection{Imposing consistency across degrees}
Consider now the data of $D_0=\J_n-I$. Keep the same total masses
and observed marginals for $0\le k\le n$, but require all candidate
measures to be the coefficients of \emph{one} series \eqref{eq:QR}
with a common nonnegative zero-diagonal matrix $D$. The quantity to
recover is the normalized permanent $\per(I+D)$.

\begin{mainthm}[Recovery from the data of the all-ones matrix]\label{thm:D}
For $n\ge4$, each of the three observations determines $\per(I+D)=n!$
using at most two sites for $F$ and one site for $R$. In fact the
data in degrees $2,3,4$ already force $D$ to be positively diagonally
similar to $D_0$.

For $F$, even all one-site count distributions at every degree can agree
while the normalized permanents differ by an exponential factor along
$n\in4\N$. This occurs with $I+D$ positive and entry ratio $O(n)$.
For $R$, totals alone can fail already for $n=4$.
\end{mainthm}

For $s=1$ and $R$, Theorem~\ref{thm:C} gives a relaxed upper
endpoint of $n!\exp(n+o(n))$ on $\J_n$. Requiring a single
matrix reduces this endpoint to $n!$. We now consider recovery
uniformly over all nonnegative matrices.

\subsection{Worst-case thresholds for exact recovery}
Fix $Q\in\{F,R\}$ and an observation $\phi$. Let $s_Q^\phi(n)$ be the
least $s$ with the following property. Whenever two nonnegative
zero-diagonal matrices $D,D'$ give the same degree totals and the same
joint $\phi$-masses on \emph{every} set of at most $s$ sites in degrees
$0,\ldots,n$, their normalized permanents agree. Write $\mathrm{par}$
for parity and $\mathrm{cnt}$ for full counts. The condition compares
labeled sites. The data do not include the entries of the matrix.

\begin{mainthm}[Worst-case recovery under consistency]\label{thm:E}
Put $h=\lfloor n/2\rfloor$. For $n\le3$ totals suffice. For $n\ge4$,
\[
 s_F^{\mathrm{par}}(n)=s_F^{\mathrm{cnt}}(n)=h,
 \qquad
 s_R^{\mathrm{par}}(n)=
 \begin{cases}
 h-1 & n=4,6,\\
 h   & \text{otherwise}.
 \end{cases}
\]
For full counts, $s_R^{\mathrm{cnt}}(n)=s_R^{\mathrm{par}}(n)$
except possibly at even $n\ge8$, where
\[
 h-1\le s_R^{\mathrm{cnt}}(2h)\le h .
\]
The lower bounds hold even if the support in each degree is supplied.
For odd $n\ge5$, matrices $I+D,I+D'$ with entries in $[1/2,2]$
witness the lower bound for both series, even with all coefficients
of the numerator of $R$ through degree $n$ supplied.
\end{mainthm}

At $n=8$, for example, three-site parity data for $R$ can agree when
the permanents differ by $153/16$. The full count distribution at
one site distinguishes that pair. The construction for the parity lower
bound at even $n\ge8$ allows zero entries.
The result concerns exact determination from specified observations.
The witnesses can have very small relative gaps, and the theorem gives
no running-time lower bound for algorithms with access to the matrix.

\subsection{Relation to discrete moments and coefficient extraction}
MacMahon's master theorem identifies the squarefree coefficients
of $F$ \cite[Corollary 2.2]{GJ}. Its repeated-index version gives
all coefficients \cite[Eq.~(20)]{CDM}.
Squarefree coefficient sums can be extracted by evaluations at sign
vectors, via decompositions of elementary symmetric polynomials
\cite[Theorems 2.1 and 4.1]{Lee}, \cite[Eqs.~(2)--(3)]{Pratt}.
The exact range $k\le2s+1$ also follows by ordinary inclusion--exclusion.
Beyond this range we seek the sharp upper bound compatible with the
observed marginals and the support.

The binary problems on $\J_n$ reduce by permutation symmetry to classical
univariate endpoint problems. This reduction is familiar from limited
independence \cite[Section~2]{PYY}. The structure of the dual bases is
due to Boros and Pr\'ekopa \cite{BP}, as restated in
\cite[Theorems 3.3--3.4]{BEKK}. We use the equivalent parametrization
by omitted sites in \cite[Section~6.1]{Chen}. For binomial moments the
weights in that formula form a geometric progression up to a common
factor. The movement of optimal supports for this family has also been
studied in \cite{Peronvuo}. Section~\ref{sec:moment} derives the endpoint
formula for arbitrary positive weights to make this dependence explicit.
The minimizing sites and the size of the minimum for the two walk laws
require estimates on their masses.

For full visit counts one obtains a multivariate discrete moment problem.
M\'adi-Nagy and Pr\'ekopa \cite[Theorems 2.2 and 4.1]{MN}
give interpolation and dual feasibility criteria on product grids
under divided-difference hypotheses. Polynomial interpolation on lower
sets is also classical \cite[Theorem 2.1]{CG}. Here the support is
constrained by total length. Even the two coordinates $u,v$ counting
double and triple visits satisfy $2u+3v\le k$. The proof of
Theorem~\ref{thm:A} uses that boundary twice. It permits a sharper dual
bound in even degree, and it dictates which monomials may enter a
primal perturbation. We construct the perturbation explicitly and
compare every coefficient with the available walk mass. This last
comparison yields a nonnegative measure with the required marginals.

The fixed-layer calculation for repeat indicators involves two
classical results. For $F$, the repeated-index permanent counts
permutations avoiding prescribed blocks, as in the generalized
derangement formula of Even and Gillis \cite[Theorem 1.1]{Nic}.
Before imposing avoidance, the sum in Section~\ref{sec:proofB}
is a Laguerre polynomial to which Perron's asymptotics apply
\cite[Eq.~(3)]{DHM}. A probabilistic proof lets us track the
avoidance factor and the numerator of $R$ simultaneously.
On complete support, the last step of the recovery argument in
Theorem~\ref{thm:D} is a special case of the diagonal similarity
criterion of Engel and Schneider \cite[Theorem 3.5]{ES}.
Here we derive the required principal minors from the observed marginals.

\subsection{Relation to matrix reconstruction}
The full visit counts for $F$
give exactly the characteristic polynomials of the labeled submatrices
obtained by deleting at most $s$ sites, including the original matrix
(Section~\ref{sec:observables}). In spectral reconstruction for digraphs,
Bankoussou-mabiala et al.~\cite[Propositions 8--9]{BBC}
give a pair agreeing on all proper induced subdigraphs for a generalized
characteristic polynomial. Aravind et al.~\cite[Appendix B]{ACG}
give positive matrices agreeing in every proper principal minor.
Their last example uses a path with one end reversed. The full
determinants differ, so the discrepancy is visible in the degree
totals alone. Our construction replaces vertices of the path by pairs.
The resulting difference of marked determinants is a product of
differences of markers. This cancellation pattern is classical in
the theory of trades \cite[Lemma 4]{GKKK}. We have to realize it by
nonnegative matrices, control the entrywise square in $R$, and prove
that the change survives extraction of the permanent.

Parity of a random subset also has a determinantal interpretation in
the theory of determinantal point processes \cite[Eq.~(3.1)]{Poinas}.
Here the visits have multiplicities and their total degree is observed.
In particular, parity in $R$ retains just the unmarked numerator in
addition to the full count data for $F$. For even $n$ we exploit this
distinction by transposing a four-site block. Its coupling to the other
sites has rank two. For comparison, the rank-one cut-transposes of
Chatterjee et al.~\cite[Theorem 1.1]{CGGR} preserve every principal
minor. Such an operation alone cannot change the permanent.

\paragraph{Organization.}
Section~\ref{sec:basic} establishes the moment formulations.
Section~\ref{sec:mass} estimates the available masses and
Section~\ref{sec:proofA} constructs the perturbation for full counts.
Section~\ref{sec:proofB} treats repeat indicators.
Sections~\ref{sec:quotient} and~\ref{sec:consistent} compare the two
series before and after imposing consistency.
Section~\ref{sec:observables} identifies the information carried by
the two series, and Section~\ref{sec:witness} proves the lower bounds
in Theorem~\ref{thm:E}. Appendix~\ref{app:finite} gives exact finite
computations. Appendix~\ref{app:full} treats the remaining distinction
between full counts and parity in even size.

\section{From closed walks to discrete moments}\label{sec:basic}
For a directed closed walk $\gamma$ write $w_\gamma$ for the product
of the corresponding entries of $zXD$. Identify walks up to cyclic
rotation. A walk is primitive if it is not a proper power.
Immediate returns are allowed and loops of length one are absent.
Expanding $-\log\det(I-zXD)$ in traces and grouping repetitions gives
\begin{equation}\label{eq:euler}
 F=\prod_{\gamma\ \text{primitive}}(1-w_\gamma)^{-1},
 \qquad R=\prod_{\gamma\ \text{primitive}}(1+w_\gamma).
\end{equation}
Indeed a $j$-fold repetition contributes $w_\gamma^j/j$ to the logarithm,
and the numerator of $R$ supplies $1-w_\gamma^2$ for each $\gamma$.
The squarefree terms are collections of vertex-disjoint simple cycles.
Extending them by fixed points proves \eqref{eq:sq}.

For later use let $D[q]$ repeat both index $i$ of the rows and index $i$
of the columns $q_i$ times. The master theorem gives
\begin{equation}\label{eq:clone}
 0\le [z^kx^q]R\le [z^kx^q]F=\frac{\per D[q]}{\prod_i q_i!}.
\end{equation}
One can see the equality directly by labeling visits of each type
and decomposing permutations of the labels into cycles. A cycle of
length $j$ in the exponential formula contributes
$\tr((zXD)^j)/j$, with $j$ choices of an initial labeled visit.
Dividing by the label factorials gives the displayed coefficient.

\subsection{One length constraint and three observation spaces}\label{sec:upper}
Fix $k$, write $H=\lfloor k/2\rfloor$ and suppress the subscript on
$\langle\cdot\rangle_k$. The parity statistic $J$ and an auxiliary sum
$C$ satisfy
\[
 J=\frac{k-\#\{i:q_i\text{ odd}\}}2,\qquad
 C=\frac12\sum_{q_i\text{ even}}q_i,\qquad
 0\le T\le J\le H,\quad 0\le C\le J.
\]
The target is $T=0$ or, equivalently, $J=0$.
A polynomial of degree at most $s$ in a sum of single-site statistics
is a linear combination of functions of at most $s$ sites. For $H\le s$
the polynomial $\prod_{i=1}^H(1-y/i)$ equals the target indicator on
$y=T,J$. For $H>s$ put $r=H-s$ and define the polynomial
\begin{equation}\label{eq:p}
 p_L(y)=\frac{\binom{L-y}{s}}{\binom Ls}\qquad(L\ge s).
\end{equation}
For integers $0\le t\le H$, cancellation of factorials gives
$p_H(t)=\binom rt/\binom Ht$, with value zero for $t>r$.
Consequently $p_H$ equals one at zero and is nonnegative on the grid.
Its degree is at most $s$, so $\langle p_H(T)\rangle$ and
$\langle p_H(J)\rangle$ give upper bounds determined by the respective
binary observations.

For full counts set $f_k=p_H(J)$ in odd degree. In even degree $k=2H$
choose one of the $k$ visits uniformly and delete it from the count
vector. This lowers $J$ by one precisely when the chosen vertex had
even count, an event of probability $C/H$. The shortened vector has
pair count at most $H-1$ and is still squarefree if the original was.
Applying \eqref{eq:p} on this smaller grid gives the conditional bound
\begin{equation}\label{eq:sharp}
 \begin{aligned}
 f_k&=(1-C/H)p_{H-1}(J)+(C/H)p_{H-1}(J-1)\\
    &=p_{H-1}(J)+\frac CH\big[p_{H-1}(J-1)-p_{H-1}(J)\big].
 \end{aligned}
\end{equation}
At $J=0$ one has $C=0$, while $J=H$ forces $C=H$, so evaluations
outside the smaller grid have zero multiplier. Deleting a visit
from a vector requires no relation between measures at different degrees.
The bracket in \eqref{eq:sharp} has degree at most $s-1$ (it vanishes
for $s=0$) and
\[
 4C=k+\sum_i q_i(-1)^{q_i}.
\]
Thus the bound uses products of at most $s$ signs and products of
one signed count with at most $s-1$ signs. They are obtained by
evaluating $Q$ and $x_i\partial_{x_i}Q$ at sign vectors with at most
$s$ minus signs. All coefficients through degree $n$ can be computed
in $\poly(n)\sum_{j\le s}\binom nj$ arithmetic operations by truncated
series arithmetic. The determinant denominators have constant term one.
This cost is exponential for $s$ close to $n/2$.
Writing $Z_0=M\sum_{k\le\min(n,2s+1)}c_k$, the explicit bounds in
Theorem~\ref{thm:A} are
\begin{equation}\label{eq:explicit}
 \widehat P_s^Q=Z_0+M\sum_{k=2s+2}^n\langle p_H(J)\rangle_k,\qquad
 \widehat V_s^Q=Z_0+M\sum_{k=2s+2}^n\langle f_k\rangle_k .
\end{equation}

The support matters already for \eqref{eq:sharp}. On the double and
triple grid, $J=u+v$ and $C=u$. The enclosing rectangle for $k=2H$
contains $(H,1)$ when $H\ge2$. At that forbidden cell \eqref{eq:sharp}
equals $p_{H-1}(H)=(-1)^s/\binom{H-1}s$, negative for odd $s$.
A grid enlargement can therefore invalidate a dual certificate.

\subsection{Symmetry and a classical endpoint formula}\label{sec:moment}
For $\J_n$, $D=\J_n-I$. Averaging a feasible measure over vertex
permutations preserves its value and feasibility. For repeat indicators
the mass of an intersection at $j$ specified vertices is
$\langle\binom Tj\rangle/\binom nj$. Inclusion--exclusion gives every
binary marginal from these intersections. Parity works in the same way
with $k-2J$ in place of $T$. Thus for $Y=T$ or $J$ the constraints are
exactly its moments through degree $s$. Any change of the layer masses
can be lifted by keeping the original conditional law within each layer
of positive mass.

\begin{lemma}[Endpoint formula {\cite{BP,BEKK,Chen}}]\label{lem:omitted}
Let $W_t>0$ on $0\le t\le H$ and $s<H$. Among measures on this grid
with the given moments through order $s$, the largest mass at zero is
\begin{equation}\label{eq:omit}
 W_0+\min_{t_1<\cdots<t_r}
 \sum_{i=1}^r z_{t_i}\prod_{j\ne i}\frac{t_j}{|t_i-t_j|},
 \qquad z_t=\frac{W_t}{\binom Ht},
\end{equation}
where $1\le t_i\le H$, $r=H-s$, and $t_i\equiv i\pmod 2$.
For a tuple ending in $t$ its excess over $W_0$ is at least
$z_t/\binom{t-1}{r-1}$. The tuple $1,\ldots,r$ gives $p_H$.
\end{lemma}
\begin{proof}
The dual minimizes $\sum_y W_y f(y)$ over polynomials of degree at most
$s$ with $f(0)\ge1$ and $f(y)\ge0$ at the other grid points. At optimum
$f(0)=1$ by rescaling. Positive weights make sublevel sets compact by
evaluation at distinct points. An optimal vertex has $s$ distinct
positive grid roots. Indeed, for fewer roots the polynomial
$y\prod_{j\in\mathcal Z}(1-y/j)$, with $\mathcal Z$ the positive grid
root set, gives a feasible perturbation of either sign for sufficiently
small amplitude. With $\mathcal T=\{t_1,\ldots,t_r\}$ the complement
of the roots on $[1,H]$, the vertex polynomial is
$\prod_{j\notin\mathcal T,\,1\le j\le H}(1-y/j)$.
Its sign at $t_i$ is $(-1)^{t_i-i}$, giving exactly the stated
parity condition. Evaluating its magnitude by
canceling the missing factors gives \eqref{eq:omit} by linear programming
duality. The final term is smallest for fixed $t$ when the preceding
sites are $1,\ldots,r-1$, giving the stated lower bound.
\end{proof}

For full counts put $m_j=\#\{i:q_i=j\}$. Under the uniform distribution
on one histogram the probability of a specified string of $a$ counts,
with multiplicities $b_j$, is
\begin{equation}\label{eq:hyper}
 \frac{\prod_j\fall{m_j}{b_j}}{\fall na}.
\end{equation}
Here $\fall xa$ and $\rise xa$ denote falling and rising factorials.
Since $m_0,m_1$ are affine functions of $(m_j)_{j\ge2}$, all the
constraints are equivalent to total-degree-$s$ moments of the latter
variables. The reverse implication uses strings with counts at least two
and the falling factorial basis.

\begin{proposition}\label{prop:threshold}
The target is determined for $k\le2s+1$ by any of the three observations.
For $\J_n$, $s\ge2$ and $k=2s+2\le n$, even all the count marginals
of order at most $s$ leave a nontrivial interval, for either series.
\end{proposition}
\begin{proof}
Only sharpness remains. Restrict walks to a fixed set of $k=2H$ vertices.
Let $\tau_t$ be uniform on $t$ doubles, $t$ zeros and $k-2t$ singles
there, with zero visits elsewhere. Each of its marginals is a polynomial
in $t$ of degree at most $s$ by \eqref{eq:hyper} on these $k$ vertices.
Thus $\sum_{t=0}^H(-1)^t\binom Ht\tau_t$ preserves all constraints
as a signed increment and changes the target by one.
For $t<H$ the probability that a random circular ordering has any equal
neighbors is at most $2t/(k-1)<1$, and a singleton ensures primitivity.
For $t=H$ use the word
$0,1,\ldots,H-1,0,H-1,\ldots,1$. Each letter occurs twice, so a
proper power would be a square. The two halves differ since $H=s+1\ge3$.
Thus \eqref{eq:euler} gives positive mass for every relabeling, and a
sufficiently small multiple of either sign is feasible.
\end{proof}

\section{Masses of visit histograms}\label{sec:mass}
We now take $A=\J_n$. Write $k=n-\ell$. Let $W^Y_{t,k}$ be the mass
where $Y=t$, and $W_{u,v;k}$ the mass with $u$ doubles, $v$ triples,
and no higher visits. We write $W_{u,v}$ when $k=n$.
We use the notation
\[
 a\asymp_* b\quad\Longleftrightarrow\quad
 a,b>0,\qquad |\log(a/b)|\le O(d^2/n)+o(1),
\]
with uniform errors in the stated ranges, and $a\lesssim_* b$ for
the upper inequality, allowing $a=0$. We write $b\gtrsim_*a$ for
the same inequality. In all uses $1\le d=o(n)$.
Uniform bounds of this form pass to nonnegative weighted sums with
positive comparison sum, and to products of boundedly many factors.
If $d^2/n$ grows, the notation alone cannot compare two actual
terms whose reference values differ by a polynomial factor.

\begin{lemma}\label{lem:avoid}
For a given count vector set $N(q)=k!/\prod_iq_i!$. Then
$\mu_k(q)\le N(q)$. Suppose $k\to\infty$.
\begin{enumerate}
\item If $\sum_i q_i^2/k\to\lambda<\infty$ and
$\max_i q_i=o(k)$, the ratio $[z^kx^q]F/N(q)$ tends to $\ee^{-\lambda}$.
The same holds for $R$ when $\max_i q_i\le3$, or when there are
boundedly many repeated vertices and $\max_i q_i=O(\sqrt k)$.
\item Uniformly over $\max_i q_i\le3$, the ratios for both series
are bounded below by an absolute positive constant for large $k$.
If at most $O(d)$ visits occur at repeated vertices and $k=n-O(d)$,
then $\mu_k(q)\le(\ee^{-1}+o(1))N(q)$ without a bound on the maximum.
\end{enumerate}
\end{lemma}
\begin{proof}
By \eqref{eq:clone} the ratio for $F$ is the probability that a
uniform permutation avoids all same-name cells of the repeated matrix.
There are $B=\sum_i q_i^2$ forbidden cells. For fixed $j$, the number
of ordered choices of $j$ of them in distinct rows and columns lies
between $\prod_{i=0}^{j-1}(B-2i\max q_a)$ and $B^j$ for large $k$.
Dividing by $\fall kj$ gives the $j$th factorial moment of the hit
count. It tends to $\lambda^j$, so the two Bonferroni bounds at
successive orders, followed by the order tending to infinity, give
$\ee^{-\lambda}$. For a universal upper bound, avoiding all these
cells implies avoiding the diagonal, of probability $\ee^{-1}+o(1)$.

In the numerator of $R$, a nonconstant term removes two copies
at each vertex in a set $S$ of size $a\ge2$. The determinant expansion
of a zero-one principal submatrix bounds its coefficient in absolute
value by $a!$. For $q_i\ge2$ on $S$, the contribution relative to $N(q)$
is at most
\[
 a!\,\frac{N(q-2\ind_S)}{N(q)}
 =a!\,\frac{\prod_{i\in S}q_i(q_i-1)}{\fall{k}{2a}}.
\]
For counts at most three, sum over $S$ using $\binom ka a!\le k^a$
and $\fall{k}{2a}\ge(k/\ee)^{2a}$, by the geometric mean of the
largest $2a$ of $1,\ldots,k$. The sum is $O(k^{-2})$.
With boundedly many repeated sites and maximum $O(\sqrt k)$, each
of the $O(1)$ terms is $O(k^{-a})$. The uniform lower bound for
counts at most three follows by subsequences since $1\le B/k\le3$.
\end{proof}

\begin{corollary}\label{cor:mass}
For $t=u+v=O(d)$ and $\ell=O(d)$,
\begin{equation}\label{eq:W}
 \frac{W_{u,v;k}}{n!}\asymp_*
 \frac{n^{2t+v}}{\ee\,(\ell+t+v)!\,u!v!\,2^u6^v}.
\end{equation}
For $2t+v\le k$, $0\le v\le t$, $k\to\infty$, some absolute $c_0>0$
satisfies
\begin{equation}\label{eq:tail}
 \frac{W_{t-v,v;k}}{k!\binom Ht}
 \ge c_0\,\frac{2^t\binom Ht}{(2t+1)12^v}.
\end{equation}
\end{corollary}
\begin{proof}
The number of zeros is $\ell+t+v$. Multiplying the multinomial count
of histograms on labeled vertices by $N(q)/n!$ gives
$\fall{k}{2t+v}/((\ell+t+v)!\,u!v!\,2^u6^v)$.
Here and below, for $a,\ell=O(d)$ we have
$\fall{n-\ell}a=n^a\exp(O(d^2/n))$. The forbidden-cell density tends
uniformly to one in \eqref{eq:W}. For the second assertion use just
$k$ fixed labels, invoking the constant lower bound in
Lemma~\ref{lem:avoid}. Before dividing by $\binom Ht$, the combinatorial
factor for $v=0$ is $\binom k{2t}\binom{2t}t2^{-t}$.
For $v>0$ its multiplier is
\[
 \frac{\binom tv\binom{k-2t}v}{3^v\binom{t+v}v}\ge12^{-v},
\]
since $\binom{t+v}v/\binom tv\le\binom{2v}v\le4^v$.
Use $\binom k{2t}\ge\binom Ht^2$ and $\binom{2t}t\ge4^t/(2t+1)$.
\end{proof}

\subsection{The cost of replacing a triple}
Here $H>s$, so $\ell\le2d-1$ and $1\le r\le d$. Fix $1\le t\le r$.
Set $a_j=m_j$ for $j\ge2$, $b_j=\lfloor j/2\rfloor$,
$e_j=\ind_{\{j\ \text{even}\}}$, and $f=\sum_{j\ge2}e_j a_j$.
Then $J=\sum b_ja_j=t$ and $C=\sum e_jb_ja_j$.
The number of visits at repeated sites is $\sum ja_j$ and the number
of zeros is $\ell+2t-f$. Define
\[
 A_{\ell,t}=\frac{n^{3t}}{\ee\,(\ell+2t)!\,t!\,6^t}.
\]
\begin{lemma}\label{lem:triple}
Uniformly in the indicated range,
\[
 \frac{W^J_{t,k}}{n!}\asymp_* A_{\ell,t},\qquad
 \frac{\langle C\ind_{\{J=t\}}\rangle}{n!}\asymp_*
 \frac{3t(\ell+2t)}{n}\,A_{\ell,t}.
\]
\end{lemma}
\begin{proof}
The lower bounds use $t$ triples and, respectively, one double with
$t-1$ triples in \eqref{eq:W}. For an upper bound multiply the number
of assignments of the $a_j$ by the upper bound from
Lemma~\ref{lem:avoid}. After dividing by $n!$ the result is at most
\[
 (\ee^{-1}+o(1))\,
 \frac{n^{\sum ja_j}}{(\ell+2t-f)!\prod_{j\ge2}a_j!(j!)^{a_j}}.
\]
Relative to $A_{\ell,t}$ this is at most
$(1+o(1))\prod_{j\ne3,\,j\ge2}\lambda_j^{a_j}/a_j!$, where
\[
 \lambda_j=\frac{(6t)^{b_j}(\ell+2t)^{e_j}}{j!\,n^{3b_j-j}} .
\]
Indeed $t!/a_3!\le t^{t-a_3}$ and the zero factorial contributes
at most $(\ell+2t)^f$. In particular
$\lambda_2=3t(\ell+2t)/n$, $\lambda_5=O(t^2/n)$, and the ratio
$\lambda_{j+2}/\lambda_j=6t/(n(j+1)(j+2))$ controls both tails
starting at $2$ and $5$. Thus $\sum_{j\ge2,\,j\ne3}\lambda_j=O(d^2/n)$ and
$\sum_{j\ \text{even}}b_j\lambda_j=\lambda_2(1+O(d/n))$.
Summing the product bound freely gives the exponential of the first
sum, with the second sum as multiplier for the $C$-weighted bound.
\end{proof}

\section{Sharp parity and count bounds}\label{sec:proofA}
\subsection{Upper bounds}
For $1\le t\le r$ put
\[
 D_{\ell,t}=\frac{n^{2t}}{\ee\,3^t(\ell+2t)!}.
\]
By \eqref{eq:p} and Lemma~\ref{lem:triple} the parity bound at layer
$t$, divided by $n!$, is $\asymp_* \binom rt D_{\ell,t}$. For $j=r-t$,
\begin{equation}\label{eq:layersum}
 D_{\ell,r-j}/D_{\ell,r}\le \alpha^j,\qquad
 \alpha=3(\ell+2r)^2/n^2 .
\end{equation}
Hence summing over $t\ge1$ gives $\asymp_* D_{\ell,r}$ since
$(1+\alpha)^r\le\exp(O(d^3/n^2))$.
For even $k$ the two multipliers in \eqref{eq:sharp}, relative to
$p_H(t)$, are
\[
 (1-C/H)\frac H{H-t}\frac{r-t}r,\qquad \frac Cr .
\]
For $t>r$ the bound in \eqref{eq:sharp} vanishes on the support,
including at $t=H$ where the unshifted multiplier is zero.
By the weighted estimate in Lemma~\ref{lem:triple}, the second term
summed over $t\ge1$ is $\asymp_* 3(\ell+2r)D_{\ell,r}/n$,
using $t=r$ for the lower bound. By the binomial first moment
the sum for the first term is $\lesssim_*2\alpha(1+\alpha)^{r-1}D_{\ell,r}$,
using $H/(H-t)\le2$ for $t\le r=o(n)$.
Since $2\alpha n/(3(\ell+2r))=O(d/n)$, the comparison sum grows
by at most a factor $1+O(d/n)$ within the common exponential error.
Putting $g_k=k-2s-1$ and including the odd-degree case gives
\begin{equation}\label{eq:gk}
 \frac{\langle f_k\rangle_k-c_k}{n!}
 \asymp_* \frac{n^{g_k}}{\ee\,3^{\lfloor g_k/2\rfloor}(\ell+g_k)!}.
\end{equation}

The uniformity in \eqref{eq:gk} is important here. Let $b_\ell$ be
its displayed comparison term, with $\ell=0,\ldots,g-1$.
Since $\ell+g_k=g$, one has $b_{\ell+1}/b_\ell\le3/n$ and
$\sum_\ell b_\ell=L_V(1+O(1/n))$. Applying the same error envelope
to the entire sum gives the required estimate for full counts.

For parity the comparison terms with $r=d$ occur at $\ell=0$ and
also at $\ell=1$ when $p=1$. They sum to $L_P$. Within either parity
of $k$, decreasing $k$ by two multiplies $D_{\ell,r}$ by $3/n^2$.
If $n$ is even and $d\ge2$, the first odd degree, $k=n-1$, has
$D_{1,d-1}/D_{0,d}=6d/n^2$. If $n$ is even and $d=1$, all odd
degrees are exact and have zero excess. Thus the parity comparison
terms sum to $L_P(1+O(d/n^2))$. Since $L_V,L_P\to\infty$, adding
the normalized true contribution $1$ preserves both estimates.
This proves the upper half of \eqref{eq:A}.

\subsection{Parity lower bound}
Apply Lemma~\ref{lem:omitted} to $Y=J$ in each degree with $r=d$.
Every grid site has positive mass for large $n$ by \eqref{eq:tail}.
We split at $6d$ to use triples near the candidate minimum and
the simpler double-visit estimate farther away. The constant six
leaves room for the interpolation denominator in the latter range.
For a last site $t=d+j\le6d$ the triple layer \eqref{eq:W} gives
\begin{equation}\label{eq:Jlast}
 \frac{z_t}{n!\binom{t-1}{d-1}}\ \gtrsim_*\
 D_{\ell,d}\,\frac{(n^2/(3(13d)^2))^j}{\binom{t-1}j}.
\end{equation}
Here $z_t=W^J_{t,k}/\binom Ht$.
For $\beta=n^2/(3(13d)^2)$ the denominator is at most
$\beta^j(1+1/\beta)^{6d}$. The loss in \eqref{eq:Jlast} is therefore
at most $\exp(O(d^3/n^2))$.

For $t>6d$, apply \eqref{eq:tail} with $v=0$. The factor
$2^t\binom Ht/(2t+1)$ is at least
$\exp(6d\log(n/d)-O(d))$ for $t\le H/2$ by monotonicity of
$\binom Ht$ in this range, and $\exp(\Omega(n))$ for $t>H/2$.
The denominator $\binom{t-1}{d-1}$ costs at most
$\exp(d\log(n/d)+O(d))$ and $k!/n!\ge1/n$.
This dominates $D_{\ell,d}\le\exp(2d\log(n/d)+O(d))$,
since $\log n\le d\log(n/d)$ for large $n$ in this range.
Summing the lower bounds over the degrees with $r=d$ proves the
parity assertion.

\subsection{A polynomial preserving every count marginal}\label{sec:construct}
We need a perturbation that preserves many more constraints than the
moments of $J$. Work in degree $n$ and use only $u$ double visits and $v$
triple visits. A signed mass $\delta_{u,v}$ is distributed uniformly on
its histogram. By \eqref{eq:hyper}, the increment preserves the marginals
if its generating polynomial $\Psi(x,y)=\sum\delta_{u,v}x^uy^v$ vanishes
to order at least $s+1$ at $(1,1)$. We want $\delta_{0,0}=1$, and we
must avoid taking mass from small layers. To motivate the grading,
first keep $u,v$ fixed. Binomial expansion of a power of order $n$
suggests coefficients on the scale $n^{u+v}$, and \eqref{eq:W}
supplies mass on the scale $n^{2(u+v)+v}$ relative to $n!$.
Their ratio suggests canceling all nonconstant terms of weight
$u+2v<g$. We will bound the coefficients separately when $u,v$ grow.

\begin{lemma}\label{lem:psi}
Put $S=s+1$, $G=n-2S=g-1$, and suppose $0\le G\le S$.
Set
\begin{equation}\label{eq:psi}
 \boxed{\displaystyle
 \Psi(x,y)=\sum_{\substack{i,j\ge0\\ i+2j\le G}}
 \frac{\rise{S}{i+j}}{i!j!}
 (1-x)^{S-i-j}(x-y)^i(y-x^2)^j .}
\end{equation}
Then $\Psi$ has order at least $S$ at $(1,1)$, is supported on
$2u+3v\le n$ with $v\le G$, and
\[
 \delta_{0,0}=1,\qquad
 \delta_{u,v}=0\quad(1\le u+2v<g).
\]
For $d=o(n)$, $t=u+v\le6d$ and $w=t+v-g\ge0$,
\begin{equation}\label{eq:small}
 |\delta_{u,v}|\le\frac{S^t}{u!v!}\exp(O(d^2/n))
 \sum_{a=0}^{w}\binom ta .
\end{equation}
For every $t$ the bound
\begin{equation}\label{eq:large}
 |\delta_{u,v}|\le\binom ht\,\exp(O(d))(n/d)^{G}
\end{equation}
holds.
\end{lemma}
\begin{proof}
Each term vanishes to order at least $S$ at $(1,1)$. Giving $x,y$
weights $2,3$ bounds its degree by $2S+i+2j$. Its degree in $y$ is
at most $i+j$. To see the cancellation, introduce
\[
 \xi=\frac{x-y}{1-x},\qquad \zeta=\frac{y-x^2}{1-x}.
\]
These series add to $x$ and have minimum weights $1,2$, respectively,
now giving $x,y$ weights $1,2$. The untruncated expression is
$(1-x)^S(1-\xi-\zeta)^{-S}=(1-x)^S(1-x)^{-S}=1$.
Every omitted term has weight at least $G+1$, proving the cancellation.

For \eqref{eq:small}, a nonconstant coefficient of the retained sum
equals the negative of that coefficient in the omitted tail.
Only $i+j\le t$ can contribute, so $S-i-j\ge0$ for large $n$.
Choose $a$ factors $-y$ from $(x-y)^i$, $b$ factors $-x^2$ from
$(y-x^2)^j$, and $c$ factors $-x$ from $(1-x)^{S-i-j}$.
The indices must satisfy
\[
 i=u-2b-c+a,\qquad j=v-a+b,\qquad i+j=t-b-c,
 \qquad i+2j=t+v-a-c .
\]
Thus $a+c\le w$. Use $\rise S{i+j}\le S^{i+j}\exp(O(d^2/n))$
and $\binom{S-i-j}c\le S^c/c!$.
After division by $S^t/(u!v!)$, the sum of absolute contributions
is bounded by
\[
 \exp(O(d^2/n))
 \sum_{\substack{a,b,c\ge0\\a+c\le w}}
 \frac{\fall u{2b+c}\fall va}{a!b!c!\,S^b}
 \le \exp(O(d^2/n)+u^2/S)
 \sum_{a+c\le w}\binom va\binom uc .
\]
Falling factorials beyond the available number are zero. Vandermonde's
identity gives \eqref{eq:small}.

For \eqref{eq:large} use the retained terms. Their numerical prefactors
satisfy $\rise S{i+j}/(i!j!)\le\exp(O(d))(n/d)^{i+j}$, since
$d^a/a!\le\ee^d$. The last two factors of each term have absolute
coefficient sum at most $2^{i+j}$. A monomial selected from them
has ordinary degree $b$ between $i+j$ and $i+2j$. Thus
$\binom{S-i-j}{t-b}\le\binom ht$, by adjoining $b$ fixed choices
to a subset, since $S-i-j+b\le S+j\le h$.
Summing gives \eqref{eq:large}.
\end{proof}

\begin{remark}[Uniqueness on the double and triple layers]
Among polynomials in $x,y$ with $2u+3v\le n$ and order at least $S$
at $(1,1)$, the low-weight coefficients $u+2v\le G$ determine
every coefficient. Indeed, translate to $1-x,1-y$. The dimension
is the number of pairs $a,b\ge0$ with $a+b\ge S$ and $2a+3b\le n$.
Writing $a+b=S+j$ gives $b+2j\le G$, with $b\le S+j$
automatic since $G\le S$. The summands of \eqref{eq:psi}, without
their numerical factors, have exactly this cardinality. Their lowest
parts for weights $1,2$ are $x^i(y-x^2)^j$. These form a basis in
each weight by the invertible substitution $y\mapsto y-x^2$.
Thus the low-weight coefficient map is triangular by weight with
invertible diagonal blocks. In particular \eqref{eq:psi} is the unique
perturbation in this space with the stated cancellations. The dimension
count explains why an interpolation argument is possible. To make the
perturbation feasible we still need both coefficient estimates.
\end{remark}

\subsection{Nonnegativity of the perturbed measure}
All the histograms in \eqref{eq:psi} have positive original mass for
large $n$ by \eqref{eq:tail}. Since the original mass within each is
uniform, we can increase the target by
\[
 b_*=\min_{\delta_{u,v}<0}\frac{W_{u,v}}{|\delta_{u,v}|}
\]
while preserving all marginals. The minimum is over a nonempty set
since $\Psi(1,1)=0$. We show $b_*/n!\gtrsim_* L_V$.

First take $t\le6d$ with a negative coefficient. By \eqref{eq:small},
\eqref{eq:W}, and $2S\le n$,
\[
 \frac{W_{u,v}}{n!\,|\delta_{u,v}|}\ \gtrsim_*\
 \frac{n^{t+v}}{\ee\,3^v(t+v)!}
 \left(\sum_{a=0}^{w}\binom ta\right)^{-1},
 \qquad w=t+v-g\ge0 .
\]
Since $t+v\le12d$ and $v\le\lfloor(g+w)/2\rfloor$, division by $L_V$
leaves a lower bound of
$\beta^w/\sum_{a\le w}\binom ta$ inside the same error, for
$\beta=n/(36d)$. The sum is at most $\beta^w(1+1/\beta)^t$ for
$\beta\ge1$, giving a loss of at most $\exp(O(d^2/n))$.
This estimate also handles the leading layer $w=0$, where the
denominator is one. Its largest possible $v$ is $\lfloor g/2\rfloor$,
corresponding to all triples for odd $n$ and one double for even $n$.

For $t>6d$ combine \eqref{eq:large} with \eqref{eq:tail} and $v\le G$.
For $t\le h/2$ the logarithm of the resulting ratio is at least
$(6d-G)\log(n/d)-O(d)$, and for $t>h/2$ it is $\Omega(n)$.
Both dominate $\log L_V\le 2d\log(n/d)+O(d)$.
This proves the lower bound and completes Theorem~\ref{thm:A}.

\subsection{Bounded row ratios}
\begin{proposition}\label{prop:bounded}
Suppose $A$ can be scaled by positive row and column factors so that
the maximum entry divided by the minimum in each row is at most $K$.
For fixed $d\ge1$, both series and any positive matching satisfy
\[
 P_s^Q/Z=O_{K,d}(n^{2d}),\qquad V_s^Q/Z=O_{K,d}(n^g).
\]
The explicit upper bounds obey the same estimates.
\end{proposition}
\begin{proof}
Scaling preserves closed-walk products by cancellation, and scales
$Z$ and $M$ equally. Thus the entries of $I+D$ may be assumed to
lie in $[1/K,K]$. In degrees $k=n-\ell$ with $H>s$ only
$J=t\le r$ contributes to the bounds. There are $a\le t$ repeated
vertices with $b=\sum(q_i-1)_+\le2t$ excess visits. The number of
possible vectors for fixed multiplicities is $O_d(n^{a+\ell+b})$.
Here $a+b\le3t$, or $3t-1$ if $C>0$, by summing over repeated sites.

By \eqref{eq:clone} each vector has mass $O_{K,d}(n^{-\ell}Z/M)$.
To verify this, increase $D$ to $I+D$ and replace the $b$ surplus row
and column labels by distinct unused labels. At most $2b$ factors of
a permutation product change, at bounded cost, giving a principal
submatrix of size $k$. Extend its permutations by fixing the missing
$\ell$ rows. For each ordered choice of $\ell$ distinct new images
for those rows, fix a column permutation sending the old images to
the new ones and moving only their union. This changes at most
$2\ell$ factors. The missing rows reveal the chosen images, so all
$\fall n\ell$ extensions per original permutation are distinct across
the whole construction. This proves the mass bound.

It follows that the relative mass at $t$ is $O_{K,d}(n^{3t})$,
one power less when restricted to $C>0$. The parity weight is
$O_d(n^{-t})$. In \eqref{eq:sharp} the unshifted term requires
$t\le r-1$ and the shifted term requires $C>0$ with weight
$O_d(n^{-t})$. Thus an even degree gives $O_{K,d}(n^{2r-1})$
for full counts and an odd one gives $O_{K,d}(n^{2r})$.
Taking the largest powers proves the assertions.
\end{proof}

\section{Sharp bounds from repeat indicators}\label{sec:proofB}
With $T=t$ fixed, a repeated vertex can now carry order $\sqrt n$
visits. We first compute the resulting contribution for fixed $t$,
then control the sites of the endpoint formula uniformly.

\subsection{A fixed number of repeated vertices}
\begin{lemma}\label{lem:saddle}
For fixed integers $t\ge1$, $\ell\ge0$, $k=n-\ell$ and either series,
\begin{equation}\label{eq:saddle}
 \frac{W^T_{t,k}}{n!\binom Ht}\sim
 \frac{2^t \ee^{-2-t/2}t^{(t-\ell)/2-1/4}}{2\sqrt\pi}\,
 n^{-(t+\ell)/2-1/4}\exp(2\sqrt{tn}).
\end{equation}
\end{lemma}
\begin{proof}
Choose the $t$ repeated names. If they receive $m$ visits in total,
the other $n-t$ names contain $\ell+m-t$ zeros. Replace the mass
temporarily by $N(q)$ and allow the chosen names to receive arbitrary
counts. The resulting sum per choice, divided by $k!$, is
\[
 S_{n,t}=\sum_{m\ge0}\binom{n-t}{m+\ell-t}\frac{t^m}{m!},
\]
with out-of-range binomials zero. Given $m$, the chosen counts have
a uniform-cell multinomial law. The sum is exactly the generalized
Laguerre polynomial $L_k^{(\ell-t)}(-t)$. Perron's formula
\cite[Eq.~(3)]{DHM} gives the unrestricted leading term for
$\ell-t\ge0$. For $\ell-t=-a<0$ the defining sum gives
$L_k^{(-a)}(-t)=t^a(k-a)!\,L_{k-a}^{(a)}(-t)/k!$.
To restore both restrictions, we use a representation that also
identifies the typical multiplicities.

Write $b=\ell-t$, $\lambda=\sqrt{tn}$, and let $U,V$ be independent
Poisson variables of mean $\lambda$. Pairing $U=m$ with $V=m+b$
in their joint mass function gives
\begin{equation}\label{eq:poisson}
 S_{n,t}=n^b \lambda^{-b}\ee^{2\lambda}
 \E\left[\ind_{\{V-U=b\}}\frac{\fall{n-t}V}{n^V}\right].
\end{equation}
The factorial ratio is zero for $V>n-t$. The probability of $V-U=b$
is asymptotic to $1/(2\sqrt{\pi \lambda})$. Indeed its Fourier integral is
\[
 \frac1{2\pi}\int_{-\pi}^{\pi}
 \exp\{2\lambda(\cos\theta-1)-\mathrm i b\theta\}\,d\theta .
\]
Scale by $\lambda^{-1/2}$ and use $1-\cos\theta\ge2\theta^2/\pi^2$ on this
interval to obtain the Gaussian integral.

Conditionally on $V-U=b$, $U/\lambda,V/\lambda\to1$ in probability by Chebyshev's
inequality, since the unconditional tail at fixed relative distance is
$O(\lambda^{-1})$. The factorial ratio is bounded by one and converges in
probability to $\ee^{-t/2}$ by expanding its logarithm. Given $m=U$,
each chosen count is $(1+o_{\mathbb P}(1))\lambda/t$. In particular all
are at least two with conditional probability tending to one. On this
typical set, the singleton names contribute $(1+o(1))k$ to
$\sum_iq_i^2$ and the chosen names contribute another $(1+o(1))k$.
By Lemma~\ref{lem:avoid}, the factor $\mu_k(q)/N(q)$, set to zero
if the chosen counts fail the restriction, tends to $\ee^{-2}$ in
conditional probability. The integrand factors are bounded. Inserting
this last factor in \eqref{eq:poisson} therefore multiplies the
asymptotic by $\ee^{-2}$. Finally multiply by
$k!\binom nt/(n!\binom Ht)\sim 2^t n^{-\ell}$ to obtain \eqref{eq:saddle}.
\end{proof}

\subsection{Uniform control of the last site}
\begin{lemma}\label{lem:heavy}
Let $1\le a=o(n)$ and $h=\lfloor n/2\rfloor$. Then
\begin{equation}\label{eq:heavy}
 \min_{a\le t\le h}\log\frac{W^T_{t,n}}{n!\binom ht}
 \ \ge\ (2-o(1))\sqrt{an}.
\end{equation}
\end{lemma}
\begin{proof}
Put $\omega=\sqrt{an}$, $\Lambda=\log(n/a)$ and $t_0=\lceil 8\omega/\Lambda\rceil$.
Then $a=o(t_0)$ and $t_0=o(\omega)$. For $t_0\le t\le h/2$,
\eqref{eq:tail} with $v=0$ suffices since
$\log\binom h{t_0}\ge t_0\log(h/t_0)=(4+o(1))\omega$.
For $t>h/2$ the factor $2^t$ suffices.

For $a\le t<t_0$, choose $t$ names and give a designated $a$ of them
each $m=\lfloor(1-\epsilon)\sqrt{n/a}\rfloor$ visits, where
$\epsilon=(a/n)^{1/4}$. Give the others two visits each.
There are $b=am+t-2a=(1+o(1))\omega$ zeros and there are singletons.
In a uniform circular arrangement the expected number of equal adjacent
pairs is
\[
 \frac{am(m-1)+2(t-a)}{n-1}\le1-\epsilon
\]
for large $n$, since $t_0/n=o(\epsilon)$. A proportion at least
$\epsilon$ gives primitive walks without loops. Counting each up to
rotation and using $\binom nt\ge\binom ht$ gives
\[
 \frac{W^T_{t,n}}{n!\binom ht}
 \ge\frac{\epsilon}{n}\,
 \frac{\binom{n-t}b}{(m!)^a2^{t-a}}.
\]
Replace $b$ by $b_0=am-2a\le b\le(n-t)/2$. Stirling's formula gives
\[
 \log\binom{n-t}{b_0}-a\log(m!)
 =am\left(2+\log\frac n{am^2}\right)
 +O\left(a\log(\ee n/a)+\frac{(t+am)am}{n}+\log n\right).
\]
This is $(2+o(1))\omega$ uniformly, and the remaining logarithmic losses
are $o(\omega)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
For the lower bound take $k=n$, $a=d$ in Lemma~\ref{lem:heavy}, and
use \eqref{eq:omit}. The loss $\log\binom{t-1}{d-1}$ is uniformly
$O(d\log(\ee n/d))=o(\sqrt{dn})$. For the upper bound only
$t\le r\le d$ contributes to $p_H(T)$, in degrees $\ell\le2d-1$.
For $1\le t\le r$ the multinomial estimate gives
\begin{align*}
 \frac{W^T_{t,k}}{n!}
 &\le\frac{k!}{n!}\binom nt
 \sum_{m\ge2t}\binom{n-t}{\ell+m-t}\frac{t^m}{m!}\\
 &\le\exp(O(d^2/n))\,\frac{(nt)^t}{(t!)^2}
 \sum_{j\ge0}\frac{(nt)^j}{(j!)^2}.
\end{align*}
Use $j=m-t$, $(j+t)!\ge j!t!$, and
$k!/n!\le n^{-\ell}\exp(O(d^2/n))$. The sum is bounded by
$\exp(2\sqrt{nt})$, by squaring the exponential series.
All prefactors and the number of terms outside this sum cost
$o(\sqrt{dn})$ in the logarithm. This proves the logarithmic estimate.

Now fix $d$. At each unresolved degree $\ell,r$ are bounded.
The tuple $1,\ldots,r$ has excess
$\sum_{t=1}^r\binom rt z_t$, asymptotic to $z_r$ for $Y=T$ by
Lemma~\ref{lem:saddle}. Every other tuple ends at $t\ge r+1$.
Restrict to $k$ fixed labels and apply Lemma~\ref{lem:heavy} with
$a=r+1$ on these labels. The penalties from $k!/n!$ and
$\binom{t-1}{r-1}$ cost $O_d(\log n)$ in the logarithm.
Thus every competing excess divided by $n!$ is at least
$\exp((2-o(1))\sqrt{(r+1)n})$, strictly larger for large $n$.
The stated polynomial is optimal. Among the degrees with $r=d$,
$\ell=1$ when present loses a factor of order $n^{1/2}$ relative to
$\ell=0$ by \eqref{eq:saddle}. The remaining degrees have smaller $r$.
This proves \eqref{eq:B}.

For $Y=J$ the tuple $1,\ldots,r$ likewise has excess asymptotic to
$z_r$, now of order $n!\,n^{2r}$ by Lemma~\ref{lem:triple}. For any
fixed $t>r$, the last-site bound has order $n!\,n^{2t}$.
Uniformly for $K\le t\le H/2$, \eqref{eq:tail} with $v=0$ gives at
least a constant times $n!\,n^{K-\ell-r+1}$ after division by
$\binom{t-1}{r-1}$, using $\binom Ht\ge\binom HK$ and
$2^t/(2t+1)$ bounded below. Choose $K>3r+\ell$. The remaining range
$t>H/2$ is exponential after normalization. This proves eventual
optimality for parity as well.
\end{proof}

\section{The effect of excluding repeated primitive walks}\label{sec:quotient}
The interval inclusion in Theorem~\ref{thm:C} follows from
\[
 F-R=R\left(\frac1{\det(I-z^2X^2D^{\circ2})}-1\right).
\]
The difference has nonnegative coefficients supported on nonsquarefree
vectors. Add its degree-$k$ coefficients to any feasible measure for $R$.
The new measure fits the data for $F$ and has the same target mass.

\subsection{Moving mass by histogram interpolation}
We give a common argument for both lower bounds in
Theorem~\ref{thm:C}. Let $N$ coordinates have nonnegative counts
summing to $N$. Suppose we have an exchangeable finite measure and
the target is the all-ones vector, of positive mass. Take a finitely
supported rational probability vector $\rho$ of mean one with
$\rho_2>0$, and common denominator $b$. Consider the histograms
\[
 m_j(t)=N\ind_{\{j=1\}}+tb(\rho_j-\ind_{\{j=1\}}),\qquad
 t_i=\lfloor N/b\rfloor-s+i,\quad 0\le i\le s .
\]
For $s=o(N)$ the $t_i$ are positive for large $N$. Let $\tau_t$ be
the uniform probability measure on the indicated histogram.
By \eqref{eq:hyper} every required marginal of $\tau_t$ is a polynomial
of degree at most $s$ in $t$. Lagrange interpolation at zero gives
coefficients $a_i$ for which $\tau_0-\sum_i a_i\tau_{t_i}$ preserves
these marginals. The consecutive nodes give
\[
 \sum_i|a_i|\le\sum_{i=0}^s\frac{N^s}{i!(s-i)!}
 =\frac{(2N)^s}{s!}=\exp(o(N)).
\]
If all node histograms have mass at least $L>0$, multiplying the
increment by $L/\sum_i|a_i|$ preserves nonnegativity and increases
the target by that amount.

\subsection{Almost disjoint pairs}
Take the block matrix in Theorem~\ref{thm:C}. First let $\eta=0$ and
use $F$ in degree $2m$. Each pair supports a single primitive walk,
its two-cycle. The vector of numbers of uses of these cycles has
sum $m$ and unit mass at every composition. Observing $s$ vertices
reveals at most $s$ pair counts. Apply the preceding argument with
$N=m$ and $\rho$ of entropy at least $\log 4-\epsilon$. Such a vector
is obtained from the geometric law $2^{-j-1}$ by retaining $2\le j\le B$
and solving for $\rho_0,\rho_1$ to preserve total mass and mean.
The entropy tends to $\log4$ as $B\to\infty$. The node masses
$m!/\prod_j m_j(t_i)!$ are at least $\exp((\log4-\epsilon-o(1))m)$
by Stirling's formula, uniformly in $i$. The same increase in the
target is feasible for positive $\eta$ by adding the coefficientwise
nonnegative difference of the two $F$ measures.

To bound the original masses write $D=D_0+E$, with $D_0$ the permutation
swapping each pair. Since $\tr(D_0^{j-1}E)=0$ and $0\le E\le\eta\J_n$
entrywise,
\[
 \mathcal L=\sum_{j=1}^n\frac{\tr D^j-\tr D_0^j}{j}
 \le\sum_{j=1}^n\frac{(1+n\eta)^j-1-jn\eta}{j}
 =O_c(n^4\eta^2).
\]
Indeed a term with $a\ge2$ occurrences of $E$ has trace at most
$(n\eta)^a$ since $D_0\J_n=\J_n D_0=\J_n$, and $jn\eta\le c$.
The total weight of primitive walks of length at most $n$ leaving
their original pair is bounded by $\mathcal L$.
For $R$, multiplying $(1+z^2)^m$ by their factors in \eqref{eq:euler}
bounds the mass through degree $n$ by $2^m\exp(\mathcal L)$.
For $F$ exponentiate the trace difference to bound that mass by
$\binom{2m}m\exp(\mathcal L)$, using the sum through degree $2m$ of
$(1-z^2)^{-m}$. Now $2^m\le Z\le2^m\exp(\mathcal L)$. Letting $\epsilon$
decrease to zero proves the pair assertions.

\subsection{The all-ones matrix with few observations}
For $Q=F,R$, the total mass through degree $n$ is at most $(n+1)n^n$
by Lemma~\ref{lem:avoid} and the multinomial theorem. For a matching
lower bound on the exponential scale take $N=n$, degree $n$, and
a rational $\rho$ of finite support with $\rho_1,\rho_2>0$ and
\[
 \theta=\sum_j j(j-1)\rho_j<1,\qquad
 -\sum_j\rho_j\log(\rho_j j!)>1-\epsilon .
\]
The Poisson law of mean one gives equality at $1$ in both expressions.
Truncate and adjust the first two probabilities as above. This strictly
reduces $\theta$ and makes the second quantity arbitrarily close to one.
Approximate the entries for $j\ge2$ by rationals and readjust.

At every node the expected number of equal neighbors in a random
circular ordering is $\sum_j j(j-1)m_j(t_i)/(n-1)=\theta+o(1)$.
Singletons ensure primitivity. The node mass is thus at least
\[
 \frac{n!}{\prod_jm_j(t_i)!}\,\frac{1-\theta}{2n}\,
 \frac{n!}{\prod_j(j!)^{m_j(t_i)}}\ge n!\exp((1-\epsilon-o(1))n).
\]
The histogram increment proves the desired lower bound for full counts
and hence for both binary observations. This completes
Theorem~\ref{thm:C}.

\section{Exact recovery at the all-ones matrix}\label{sec:consistent}
We prove Theorem~\ref{thm:D}. Throughout this section, the measured
quantities agree with those of $D_0=\J_n-I$, and $D$ is a single
nonnegative zero-diagonal matrix used at all degrees. Write
$w_{ij}=D_{ij}D_{ji}$ for $i\ne j$ and $b_i=\sum_{j\ne i}w_{ij}$.
For both series the degree-two and degree-three total masses give
\begin{equation}\label{eq:tiny}
 \sum_{i<j}w_{ij}=\binom n2,\qquad
 \sum_{i<j<k}(D_{ij}D_{jk}D_{ki}+D_{ik}D_{kj}D_{ji})=2\binom n3.
\end{equation}

\subsection{Recovering the two-cycle weights}
It suffices to show that every $w_{ij}=1$. Indeed the two directed
products on each triangle would then be reciprocal. Their sum is at
least two, so equality in \eqref{eq:tiny} forces both products to be
one on every triangle. Setting $p_1=1$ and $p_i=D_{1i}$ for $i\ne1$
gives $D_{ij}=p_j/p_i$ for $i\ne j$. This proves the claimed similarity
and makes every permutation product of $I+D$ equal to one.

For $F$, the mass in degree two at which $i,j$ both have odd counts
is $w_{ij}$. The same test is available from full counts. With repeat
indicators, the degree-four mass at which $i,j$ are both repeated is
$w_{ij}^2$, since only two copies of their two-cycle are possible.
Each test therefore recovers $w_{ij}=1$.

For $R$, that last configuration is absent. The only nonsquarefree
type in degree four has counts $2,1,1$. If $i$ is repeated and $j,k$
are singletons, the two distinct two-cycles contribute $w_{ij}w_{ik}$.
The primitive walk $i,j,i,k$ contributes the same weight. Hence the
mass $r_i$ with a repeat at $i$ satisfies
\begin{equation}\label{eq:recover}
 r_i=2\sum_{\substack{j<k\\j,k\ne i}}w_{ij}w_{ik}
     =b_i^2-\sum_{j\ne i}w_{ij}^2
     \le\frac{n-2}{n-1}b_i^2 .
\end{equation}
Repeat indicators or full counts give $r_i=(n-1)(n-2)$ for each $i$.
Thus $b_i\ge n-1$. The first equality in \eqref{eq:tiny} gives
$\sum_i b_i=n(n-1)$, forcing equality throughout \eqref{eq:recover}.
With parity alone, the one-site odd mass at degree two gives $b_i=n-1$.
In degree four, $J$ is now the indicator of a repeat anywhere, so
one-site parities determine $\langle J\rangle_4=\sum_i r_i=n(n-1)(n-2)$.
Once again all inequalities in \eqref{eq:recover} are equalities.
Equality in Cauchy--Schwarz forces the $w_{ij}$ in each row to be
equal, hence equal to one.

\subsection{An exponential ambiguity for the inverse determinant}
Consider $I+D=\J_n+E>0$ with $E$ zero on the diagonal,
$\J_n E=E\J_n=0$ and $E^2=0$. Since $D_0 E=E D_0=-E$,
\[
 I-zD=(I-zD_0)\left(I-\frac{zE}{1+z}\right),\qquad
 (I-zD)^{-1}=(I-zD_0)^{-1}+\frac{zE}{(1+z)^2}.
\]
The determinant is unchanged, as are all diagonal entries of the
inverse. By the matrix determinant lemma, setting just $x_i=x$
and all other markers to one multiplies $\det(I-zD)$ by
\[
 1-(x-1)\big((I-zD)^{-1}_{ii}-1\big).
\]
Thus the entire one-site series of $F$ agrees at every vertex.
The supports agree as well, since all off-diagonal entries are positive.
For example, $E=\epsilon(e_1-e_2)(e_3-e_4)^{\mathsf T}$ with
$0<\epsilon<1$ gives $\per(I+D)=n!+2\epsilon^2(n-2)!$ by expansion
in the first two rows.

For the exponential gap let $n=2m$ with $m$ even and choose a constant
$2/\ee<\rho<1$. Let the upper right $m\times m$ block of $E$ be
$\rho(mI_m-\J_m)$ and set all other entries to zero. This block has
zero row and column sums. Its position gives $E^2=0$ and a zero
diagonal. The smallest entry of $I+D$ is $1-\rho>0$, and the ratio
of largest to smallest entry is $O_\rho(n)$.
Match $j=m/2$ of the first $m$ rows to the corresponding diagonal
positions in the upper right block. Match the remaining top rows
injectively into the left block and complete the bottom rows arbitrarily.
Each such permutation determines the chosen $j$ rows, and its weight
is at least $(\rho m)^j$. Consequently
\[
 \frac{\per(I+D)}{(2m)!}
 \ge\frac{\binom mj(\rho m)^j(m!/j!)m!}{(2m)!}
 =\exp\left(\frac m2\log(\rho\ee/2)+O(\log m)\right),
\]
where the last equality follows from Stirling's formula.

\subsection{Totals alone for the quotient}
For $n=4$ the reference totals in degrees zero through four are
$1,0,6,8,33$. Consider the matrix
\[
 D=\begin{pmatrix}
 0&2&1&x\\
 1&0&1&c\\
 1&\epsilon&0&b\\
 1&\epsilon&\epsilon&0
 \end{pmatrix}.
\]
At $\epsilon=0$ every cycle passes through vertex one. The only
nonzero two-cycle weights are $w_{12}=2$, $w_{13}=1$ and $w_{14}=x$.
The total masses in degrees two through four are
\[
 3+x,\qquad 2+2c+b,\qquad 2b+(3+x)^2-(5+x^2).
\]
No two cycles are disjoint, so the only squarefree contribution in
degree four is the cycle $1,2,3,4,1$ of weight $2b$. The remaining
mass $(3+x)^2-(5+x^2)$ is $r_1$ in \eqref{eq:recover}.
Taking $(x,c,b)=(3,1/4,11/2)$ gives the desired totals and
$\per(I+D)=1+6+8+11=26$.
The three totals are polynomial functions with Jacobian determinant
$4$ in $(x,c,b)$ at this point. By the implicit function theorem we
can keep all three totals fixed for sufficiently small positive
$\epsilon$ with positive $x,c,b$. The permanent remains different
from $24$ by continuity, and the support now agrees with the reference
support. This completes Theorem~\ref{thm:D}.

\section{Worst-case recovery from local observations}\label{sec:observables}
We prove Theorem~\ref{thm:E}. The upper bound $h$ follows from
Section~\ref{sec:upper}. Through degree three, every walk collection is
squarefree because there are no loops of length one. At $n=4$ the
rank-one perturbation in Section~\ref{sec:consistent} shows that one
site fails for $F$, and the last example there shows that totals fail
for $R$. Section~\ref{sec:witness} supplies all larger lower bounds.

\subsection{Equivalent descriptions of the local data}
Write $P_D(z,x)=\det(I-zXD)$ and $N_D(z,x)=P_{D^{\circ2}}(z^2,x^2)$.
We use $F_D=1/P_D$ and $R_D=N_D/P_D$ through degree $n$.

\begin{proposition}\label{prop:information}
For $s\ge1$, parity and full counts for $F$ carry the same information.
For $R$, parity gives exactly this information and $N_D(z,\mathbf1)$.
Full counts for $R$ are equivalent to full counts on the same sets
of sites for $F_D$ through degree $n$ and for $F_{D^{\circ2}}$
through degree $h$.
\end{proposition}
\begin{proof}
Fourier inversion equates joint parity data with evaluations at sign
vectors with at most $s$ negative entries. Since $x_i^2=1$, the
numerator $N_D(z,x)=N_D(z,\mathbf1)$ cancels in the ratio for $R_D$.
Thus for $Q\in\{F_D,R_D\}$ we have
\[
 \frac{Q(z,\mathbf1)}{Q(z,x)}
 =\frac{P_D(z,x)}{P_D(z,\mathbf1)}=:\Pi_D(z,x).
\]
The last ratio is multiaffine in $x$. Interpolation gives $\Pi_D$ on
each set of at most $s$ sites with the other markers fixed at one.
Homogeneity in the markers at each degree gives
\[
 z\frac{d}{dz}\log P_D(z,\mathbf1)
  =\sum_i\partial_{x_i}\Pi_D(z,\mathbf1)
  =\frac12\sum_i\big(1-\Pi_D(z,\mathbf1-2e_i)\big).
\]
Since $P_D(0,\mathbf1)=1$, this determines $P_D(z,\mathbf1)$ and
hence $P_D$ and $F_D$ on each set. For $R$ we can now multiply by
$P_D$ to recover the numerator at $\mathbf1$, or on each set if
full counts are given. In the latter case halve all exponents and
invert to get the data for $F_{D^{\circ2}}$. The converse in each
assertion follows by multiplication or evaluation at signs.
\end{proof}

Setting $x_i=0$ on $U$ and $x_i=1$ elsewhere gives
$P_D=\det(I-zD[U^c,U^c])$. For $|U|\le s$ these deletion polynomials
are equivalent to full counts for $F_D$ by interpolation on the
zero-one cube. In particular, with $x^U=\prod_{i\in U}x_i$,
the coefficient of $z^{|U|}x^U$ in $P_D$ gives $(-1)^{|U|}\det D[U,U]$.
If $D$ has property $\mathcal R$ of \cite[Definition 1.1]{ACG},
agreement of principal minors through order four implies agreement
of all principal minors \cite[Theorem 1.3]{ACG}. Thus four sites
determine $P_D$ and the permanent. This applies in particular when
all off-diagonal entries are positive and all $2\times2$ minors with
four distinct indices are nonzero, a generic condition in this class.

\paragraph{A nonuniform example where one site suffices.}
Let $n\ge4$ and take a symmetric reference matrix $D_*$ with
$D_{*,ij}=\sqrt{\alpha_i+\alpha_j}$ for $i\ne j$, where $\alpha_i>0$.
One-site parities for $R$ determine the permanent without assuming
symmetry of the candidate $D$. Put $w^*_{ij}=\alpha_i+\alpha_j$.
The degree-two masses give equal row sums for $w$ and $w^*$.
Proposition~\ref{prop:information} gives equal sums of squares via
$\sum_{i<j}w_{ij}^2=-[z^4]N_D(z,\mathbf1)$. Since
\[
 \sum_{i<j} w^*_{ij}(w_{ij}-w^*_{ij})
 =\sum_i\alpha_i\sum_{j\ne i}(w_{ij}-w^*_{ij})=0,
\]
the sum of the squared differences is zero. In each triangle the two
directed products have fixed product and hence sum at least their
reference sum. Equality of the degree-three totals forces equality
on each triangle. As in Section~\ref{sec:consistent}, applying the
triangle argument to the ratios $D_{ij}/D_{*,ij}$ gives diagonal
similarity. Two-site parities for $F$ also suffice since they give
$w$ directly.

For $F$ two sites can be necessary. Suppose that
$\alpha_i=\alpha_j\ne\alpha_k=\alpha_l$ on four distinct indices.
Add $E=\epsilon(e_i-e_j)(e_k-e_l)^{\mathsf T}$ to $D_*$, with
$0<\epsilon<D_{*,ik}$. Columns $i$ and $j$ agree outside rows $i,j$,
so $D_*(e_i-e_j)=-D_{*,ij}(e_i-e_j)$. The same holds for $k,l$.
Thus the two differences are orthogonal eigenvectors of the symmetric
resolvent $G=(I-zD_*)^{-1}$. It follows that $EGE=0$ and $GEG$ is a
multiple of $E$. The determinant and the diagonal of the resolvent
are unchanged, so all one-site counts for $F$ agree as in
Section~\ref{sec:consistent}. In the permanent the linear terms cancel
by symmetry under the exchange of $i$ and $j$, and the increase is
$2\epsilon^2\per (I+D_*)[\{i,j\}^c,\{k,l\}^c]>0$.

\subsection{The middle order for even size}\label{sec:middle}
Take $n=2h\ge4$. Let $\Delta$ mean the value for $D$ minus that for $D'$,
and set $p_S=(-1)^{|S|}\det D[S,S]$. Suppose the parity data for $R$
agree on every set of at most $h-1$ sites. Substituting $x_i=1+y_i$
in $P_D$ gives, for each $k$,
\begin{equation}\label{eq:contain}
 \sum_{|S|=k,\ S\supseteq U}\Delta p_S=0 \qquad (|U|<h).
\end{equation}
For $k<h$ take $U=S$ to obtain $\Delta p_S=0$. For a fixed $k$-set
$S$ with $k\ge h$, inclusion--exclusion over $S^c$ gives
\[
 \Delta p_S=\sum_{U\subseteq S^c}(-1)^{|U|}
             \sum_{|T|=k,\ T\supseteq U}\Delta p_T .
\]
Indeed, the only $k$-set $T$ disjoint from $S^c$ is $S$.
For $k>h$ every inner sum vanishes by \eqref{eq:contain}.
For $k=h$ only $U=S^c$ can contribute, giving
$\Delta p_S=(-1)^h\Delta p_{S^c}$.

In the rest of the proof and in Appendix~\ref{app:full} we absorb $z$
into the markers so that total degree keeps track of length.
By Section~\ref{sec:upper} the squarefree masses agree below degree
$2h$. Taking the coefficient of $x^{[n]}$ in
$F_D-F_{D'}=-(P_D-P_{D'})F_DF_{D'}$ gives
\begin{equation}\label{eq:middle}
 \Delta\per(I+D)=-\sum_{|S|=h}\Delta p_S\,[x^{S^c}]F_DF_{D'} .
\end{equation}
This complementary convolution is related to Muir's identity
as recorded in \cite[Eq.~(9)]{JC}. Here the two factors in the
coefficient come from comparing two matrices.

For $h=2,3$ put $c_S=\per D[S,S]=-p_S$ on $h$ sites. Only the two
unsplit terms $c_{S^c}+c'_{S^c}$ contribute to the coefficient in
\eqref{eq:middle}, since singletons have weight zero. Thus the difference
is $(-1)^h\sum_{|S|=h}(c_S^2-(c'_S)^2)$. For $h=2$ equality of the
degree-four numerator totals makes this zero. For $h=3$ the two
directed triangle products on $S=\{i,j,k\}$ sum to $c_S$ and the sum
of their squares is $c_S^2-2w_{ij}w_{jk}w_{ki}$. The two-site data
already give each $w_{ij}$. Equality of the degree-six numerator
totals again gives zero. This proves the sharper upper bounds.

\section{Matrices attaining the recovery thresholds}\label{sec:witness}
\subsection{A determinant difference on a path of pairs}
Write $n=2m+b$ with $m\ge2$, $b\in\{0,1,2\}$ and $m+b\ge3$.
Use $m$ ordered pairs $V_j=\{j+,j-\}$ as consecutive groups.
If $b\ge1$, prepend a singleton. If $b=2$, append a second singleton.
Let $B$ be the set of singleton vertices. Put $e=(1,1)^{\mathsf T}$,
$\sigma=(1,-1)^{\mathsf T}$ and $\ell_j=x_{j+}-x_{j-}$.
Between $V_j$ and $V_{j+1}$ use the forward block
\begin{equation}\label{eq:blocks}
 W_j=\begin{cases}
 \sigma\sigma^{\mathsf T}/2 & j\text{ odd},\\
 e\sigma^{\mathsf T}/2 & j\text{ even and } j=m-1,\\
 ee^{\mathsf T} & \text{otherwise}.
 \end{cases}
\end{equation}
Use all-ones blocks next to singletons. Each pair is incident to
exactly one factor $\sigma$, and $d_m=\lceil m/2\rceil$ blocks have
a factor $1/2$.

The $m+b$ groups, including the singletons, form a path with $m+b-1$
links. In $T$ put the forward blocks just above the block diagonal.
Include their transposes below it except on the first and last links.
All other blocks are zero. Reverse the first link to obtain $T'$,
moving its block to the opposite position and transposing it. Set
\[
 D=\J_n-I+T,\qquad D'=\J_n-I+T'.
\]
Both $I+D$ and $I+D'$ have entries in $[1/2,2]$.

\begin{lemma}\label{lem:path}
For this pair,
\begin{equation}\label{eq:path}
 P_D-P_{D'}=-2^{-d_m}x^B\prod_{j=1}^m\ell_j.
\end{equation}
If $b\ge1$, the numerators agree through degree $n$ with all markers free.
\end{lemma}
\begin{proof}
Factor out $I+X$ and write $Y=\diag(x_i/(1+x_i))$.
It remains to compare $\det(I-Y(\J_n+T))$ and its reversed version,
with the common prefactor $\prod_i(1+x_i)$. Mark each link by its
own variable, used for both directions. If a link is set to zero, the
difference vanishes. For the first link this is immediate. Otherwise
the two restrictions of $T$ to the left part are transposes and the
right parts agree. This preserves every principal minor after adding
$\J_n$. Indeed, for a block diagonal matrix $M$, transposing one block
preserves $\det M$ and $\det M\,\mathbf1^{\mathsf T}M^{-1}\mathbf1$.
The latter is the coefficient of $t$ in $\det(M+t\J)$, with the
singular case following by a scalar diagonal shift. The diagonal
markers simply weight these minors.

Thus surviving terms use every link. In the column expansion, each
oriented block and $\J_n$ can be used at most once, since each has
rank one. For a permutation the numbers of selected entries crossing
any cut in the two directions balance. In the forward version, the
first and last cuts require the single entry from $\J_n$ to go from
the last group to the first. Every intermediate link must then be used
once forwards and never backwards. In the reversed version no single
entry can balance both end cuts. We are left with one cycle visiting
one vertex in each group, with sign $-1$. Writing $y_i=x_i/(1+x_i)$,
summing its weights gives
$-2^{-d_m}\prod_{i\in B}y_i\prod_j(y_{j+}-y_{j-})$.
Multiplying back the prefactor proves \eqref{eq:path}.

For the entrywise square the perturbation is $2T+T^{\circ2}$.
The argument for a missing link still applies. When $b\ge1$,
there are $m+b=\lfloor n/2\rfloor+1$ groups, so every principal
submatrix needed for the numerator omits a group.
\end{proof}

With singleton groups only and link weights one, the same argument
gives a difference $-\prod_i x_i$. This is the path in the last
example of \cite[Appendix B]{ACG}, up to ordering the vertices as
$2,1,n,n-1,\ldots,4,3$, global transposition and the order of subtraction.
It disappears on deleting any vertex but survives at $\mathbf1$.
In \eqref{eq:path}, leaving even one pair unmarked kills the difference.
After removing the scalar, its coefficients give a minimum-volume
$[m-1]$-trade \cite[Lemma 4]{GKKK}. The positive and negative families
have $2^{m-1}$ sets each and equal inclusion counts through size $m-1$.

\subsection{The permanent difference as a sum over transversals}\label{sec:signextract}
A transversal $\tau$ contains one site of each pair and no singleton.
Write $\chi(\tau)$ for the product of the chosen signs and
$\mathcal S(\mathcal G)$ for the sum of the squarefree coefficients
of a series $\mathcal G$. Both constructions use the identity
\begin{equation}\label{eq:extract}
 \mathcal S\left(x^B\prod_j\ell_j\,\mathcal G\right)
     =(-1)^m\sum_\tau\chi(\tau)[x^\tau]\mathcal G .
\end{equation}
A squarefree monomial of $\mathcal G$ that uses a singleton or both
sites of a pair contributes zero. If it misses a pair, the two choices
from that pair cancel. For a transversal the only possible completion
selects the opposite sign in every pair.

Suppose $P_D-P_{D'}=-c\,x^B\prod_j\ell_j$. Applying
\eqref{eq:extract} to $F_D-F_{D'}=-(P_D-P_{D'})F_DF_{D'}$ gives
\begin{equation}\label{eq:permextract}
 \Delta\per(I+D)=(-1)^m c\sum_\tau\chi(\tau)[x^\tau]F_DF_{D'} .
\end{equation}
By \eqref{eq:clone}, the coefficient of $x^\tau$ sums the weights
of cycle covers of $\tau$ with each cycle colored by $D$ or $D'$.
For the path construction, expand each off-diagonal entry as the
background weight one plus its perturbation. For a fixed cover and
coloring this gives a polynomial in the chosen signs with nonnegative
coefficients. Summing against $\chi(\tau)$ retains precisely the
terms in which every sign has odd exponent, multiplying their
coefficients by $2^m$. One such term comes from a single cycle of
color $D$. Take the perturbation on every forward link between
successive pairs and the background weight on the return edge.
This also works for $m=2$. Thus \eqref{eq:permextract} is nonzero.
For $n=5$ the only cover on each transversal is a two-cycle.
Its two colors give a combined weight $2+\chi(\tau)$, so the
permanent difference is $\tfrac12\sum_\tau\chi(\tau)(2+\chi(\tau))=2$.

For odd $n\ge5$, taking $b=1$ proves the lower bound $h$ for both
series. For even $n\ge6$, taking $b=0$ gives the lower bound $h$ for
$F$, and $b=2$ gives $h-1$ for $R$. In each case the two matrices
have the same zero pattern, hence the same supports in \eqref{eq:euler}.
For the parity lower bound for $R$ at even $n\ge8$, the difficulty
with $b=0$ is that a numerator minor can meet every group.

\subsection{A four-site block for even dimensions}\label{sec:fourblock}
Let $n=2h\ge8$ and $r=h-2$. We couple two pairs $A,B$ on the left
to $r$ pairs on the right. There are no singletons.
For a square matrix $G$ and column vectors $p,q$ of matching size put
\[
 \mathcal A(G;p,q)=
 p^{\mathsf T}\operatorname{adj}(I-XG)Xq
 -q^{\mathsf T}\operatorname{adj}(I-XG)Xp ,
\]
where $X$ contains the corresponding markers. The first term is the
negative of the linear coefficient in $t$ of
$\det(I-X(G+tqp^{\mathsf T}))$, so it is multiaffine, as is the second.
Cutting the cycle at the added edge gives a simple path with initial
weight from $p$ and terminal weight from $q$. Its sign is positive.
Each disjoint cycle on the remaining selected sites contributes a
minus sign.

On the right set $E=\J_{2r}-I+T_R$, where $T_R$ has the forward
blocks \eqref{eq:blocks} with $m=r$. Only the last link is directed
forward. Each earlier link also carries the transposed block in the
reverse direction. Let $f$ be the indicator of the first pair. Then
\begin{equation}\label{eq:right}
 \mathcal A(E;f,\mathbf1)=2^{-d_r}\prod_{j=1}^r\ell_j .
\end{equation}
To see this, prepend a singleton as in Lemma~\ref{lem:path}. Its row
towards the pairs is $(\mathbf1+f)^{\mathsf T}$ and its incoming column
is $\mathbf1$. Expanding at the singleton $0$ gives the determinant
difference $-x_0\mathcal A(E;f,\mathbf1)$ upon interchanging the two.
Equation~\eqref{eq:path} gives \eqref{eq:right}.

On the left take $a=b=(1,2)^{\mathsf T}$.
Use two-by-two matrices
\[
 S_{ij}=a_i/b_j,\quad K_{ij}=\frac{\sigma_i\sigma_j}{2a_i b_j},
 \quad M=S+K,\quad H=S-K,\quad
 L=\begin{pmatrix}0&M\\ H^{\mathsf T}&0\end{pmatrix}.
\]
Extend $a,b$ by zero off $A,B$ respectively to form $u,v$ on the left.
Write $\ell_A,\ell_B$ for their pairs' marker differences. We claim
\begin{equation}\label{eq:left}
 \mathcal A(L;u,v)=\ell_A\ell_B .
\end{equation}
The two-site coefficients are $a_i b_j(M_{ij}-H_{ij})=\sigma_i\sigma_j$.
There are no terms of odd degree since the path joins opposite sides
of a bipartite graph. To check degree four, set all markers to one.
The upper right block of $\operatorname{adj}(I-L)$ equals
\[
 M\operatorname{adj}(I-H^{\mathsf T}M)
    =M-\det(M)\operatorname{adj}(H^{\mathsf T}).
\]
The transpose of the opposite block exchanges $M,H$.
As $S,K$ have rank one, $\det M=-\det H$.
The fourth-degree contribution is therefore
$-2\det(M)\,a^{\mathsf T}\operatorname{adj}(S^{\mathsf T})b=0$,
since the columns of $S$ are proportional to $a$.

Now set
\[
 C=u\mathbf1^{\mathsf T}+vf^{\mathsf T},\qquad
 D=\begin{pmatrix}L&C\\ C^{\mathsf T}&E\end{pmatrix},\qquad
 D'=\begin{pmatrix}L^{\mathsf T}&C\\ C^{\mathsf T}&E\end{pmatrix}.
\]
They are nonnegative with the same zero pattern. More generally, for
$C=up^{\mathsf T}+vq^{\mathsf T}$ the Schur complement gives
\begin{equation}\label{eq:couple}
 P_D-P_{D'}=-\mathcal A(L;u,v)\mathcal A(E;q,p).
\end{equation}
To see this, let $U=[u,v]$, $V=[p,q]$ and write
$B_L=U^{\mathsf T}(I-X_LL)^{-1}X_LU$, with $B_E$ defined using $E,V$.
Here $X_L,X_E$ restrict the markers to each side.
Then $P_D=P_LP_E\det(I_2-B_LB_E)$. Transposing $L$ transposes $B_L$,
so only the trace term changes. Taking the difference gives
\eqref{eq:couple}. Equations \eqref{eq:right} and \eqref{eq:left}
now give $\Delta P=-2^{-d_r}\ell_A\ell_B\prod_j\ell_j$.
Full counts for $F$ thus agree on $h-1$ sites.

\paragraph{The numerator.}
In \eqref{eq:couple} the supports of $u,v$ are disjoint. The same
formula therefore applies after entrywise squaring all matrices and
columns, before squaring the markers. On the left the leading
coefficients have degree two and equal
\begin{equation}\label{eq:asym}
 a_i^2 b_j^2(M_{ij}^2-H_{ij}^2)=2a_i^2\sigma_i\sigma_j .
\end{equation}
On the right, $\mathcal A(E^{\circ2};f,\mathbf1)$ has no terms of degree
less than $r$. Indeed in the bordered construction for \eqref{eq:right}
the singleton row becomes $(\mathbf1+3f)^{\mathsf T}$. Omitting any
group kills the difference by the missing-link argument.
In degree $r$ the sum of coefficients is
\[
 Q_r=\sum_{i_1,\ldots,i_r}\prod_{j=1}^{r-1}
   (2W_j+W_j^{\circ2})_{i_j i_{j+1}}
     =2^r4^{-d_r}3^{r-1-d_r}>0 .
\]
For the first equality, a contributing minor uses exactly one site
of each group. Each restricted link is then scalar, so the cut argument
of Lemma~\ref{lem:path} gives just the forward cycle. The factor $3$
at the singleton cancels on both sides. For the second, each sign occurs
on just one link. Summation leaves $1/4$ on each signed link and
$3$ on each other link.

After squaring the markers, only the two leading degrees can contribute
through $2h$. Expression \eqref{eq:asym} sums to zero over $j$.
Thus the numerator totals agree, proving equality of the $R$ parity
data by Proposition~\ref{prop:information}. Fixing $j$
and summing over $i$ gives $-6\sigma_j$. The mass visiting $j$ twice
in degree $2h$ differs by $6\sigma_jQ_r$ in $R$, since the denominators
agree there and no lower numerator degree differs.

\paragraph{The permanent.}
Apply \eqref{eq:permextract} to the $h$ pairs. Fix $i\in A$, $j\in B$
and a transversal $\tau$ of the right pairs. In this set the only
neighbors of $j$ are $i$ and the site of $\tau$ in the first right
pair, by the definition of $C$.

If the cover uses neither arc between $i$ and $j$, then $j$ forms a
two-cycle with that right site. Its weight is independent of the
site's sign, so the sum over that sign vanishes.

If the cover uses just one of the two arcs, only its weight changes
with the color of its cycle, since $C$ and $E$ are common to $D,D'$.
The other two arcs incident to $i$ or $j$ contribute $a_i$ and $b_j$.
Summing the two colors gives $a_i b_j(M_{ij}+H_{ij})=2a_i^2$,
independent of $j$, so the sum over the sign of $j$ vanishes.

If both arcs occur, they form a two-cycle of weight $M_{ij}H_{ij}$
in either color. Its contribution after summing over colors and signs is
\[
 2\sum_{i,j}\sigma_i\sigma_j M_{ij}H_{ij}
 =2\left(\frac34-\frac{63}{16}\right)\left(1-\frac14\right)
 =-\frac{153}{32}.
\]
The remaining cycles cover $\tau$ and have the same weights in
both colors. Thus
\begin{equation}\label{eq:gap}
 \Delta\per(I+D)=(-1)^{h+1}\frac{153}{32}\,2^{-d_r}
       \sum_\tau\chi(\tau)[x^\tau]F_E^2 .
\end{equation}
The sum is positive by the forward path argument of
Section~\ref{sec:signextract}. At $r=2$ it is $4$, giving the claimed
gap at $n=8$. This completes the proof of Theorem~\ref{thm:E}.

\paragraph{Scale of the gap.}
In both constructions the relative difference is at most
$\exp(-\Omega(n\log n))$ as $n$ grows. Indeed, on a transversal of size
$m$ the absolute coefficient of the product of inverse determinants
is at most $(m+1)m!3^m$ by \eqref{eq:clone}, splitting the sites
between the two colors. There are $2^m$ transversals and $m\le n/2$.
Both permanents are at least $2^{-n}(n-4)!$. In the path construction
every entry of $I+D$ and $I+D'$ is at least $1/2$. For the four-site
construction, fix the four left sites and use the same bound on the
remaining entries.

\section{Open problems}
For $n=2h\ge8$, Theorem~\ref{thm:E} leaves two possibilities for
$s_R^{\mathrm{cnt}}(n)$, namely $h-1$ and $h$. The smaller value holds
precisely when the constraints \eqref{eq:both} force the sum in
\eqref{eq:middle} to vanish. Appendix~\ref{app:full} proves this for
a class of pairs that includes the block structure of
Section~\ref{sec:fourblock}. Its eight-site example shows that the
constraints alone need not determine all principal minors.

The examples in Section~\ref{sec:witness} give very small relative
differences. The largest possible ratio of permanents with identical
marginals remains unknown near the recovery threshold. A related
problem is to bound the error in Theorem~\ref{thm:D} under small
perturbations of the marginals of the all-ones matrix.

For the relaxation \eqref{eq:lp} on $\J_n$, the exponential rate of
$V_s^Q/n!$ remains to be determined when $s/n\to\alpha\in(0,1/2)$.
In this range the coefficients of \eqref{eq:psi} compete with the
entropy of the whole visit histogram. For inhomogeneous matrices
the walk masses also depend on the reference matching.
Theorem~\ref{thm:C} compares the expansions for each fixed matching.
Choosing a matching to minimize the upper bound is a separate
optimization problem.

\appendix
\section{Finite values one vertex below exact recovery}\label{app:finite}
Here $A=\J_n$, $s=h-1$, $n\ge6$. Only $k=2h$ and, for odd $n$,
$k=2h+1$ need consideration. The following formulas assume positive
mass in each layer used. This holds in the examples in
Table~\ref{tab:finite}. The binary excess for $Y=T,J$ is simply
$\min_{t\ \text{odd}}W^Y_{t,k}/\binom ht$ by
Lemma~\ref{lem:omitted}.

For the full counts encode a signed change of histogram masses
by $\sum_m\Delta_m\prod_{j\ge2}x_j^{m_j}$. Its order at the all-ones
point must be at least $h$ by \eqref{eq:hyper}. Expanding in $1-x_j$
preserves the upper bound $k$ on weighted degree with weights $j$.
Only $(1-x_2)^h$ is possible at $k=2h$. At $k=2h+1$ one can also use
$(1-x_2)^{h-1}(1-x_3)$. Give the two terms scalar weights
$\alpha-\beta,\beta$, taking $\beta=0$ in even degree.
The changes for $t$ doubles and for $t-1$ doubles with one triple are
respectively
\[
 (-1)^t\binom ht(\alpha-t\beta/h),\qquad
 (-1)^t\binom{h-1}{t-1}\beta .
\]
The objective increase is $\alpha$. Write $U_t=W_{t,0;k}/\binom ht$.
The maximum is $\min_{i\ \text{odd}}(U_i+i\beta/h)$, where $\beta=0$ in
even degree and in odd degree
\[
 \beta=\min\left\{
 \min_{i\ \text{odd}}\frac{W_{i-1,1;k}}{\binom{h-1}{i-1}},
 \quad
 \min_{\substack{1\le i<j\le h\\i\ \text{odd},\,j\ \text{even}}}
 \frac{h(U_i+U_j)}{j-i}\right\}.
\]
Indeed the upper bound on $\alpha$ increases with $\beta$, and $\beta=0$ is feasible.
For $\beta\ge0$ the even-index lower bounds $j\beta/h-U_j$ must fit below
all the odd-index upper bounds. Combining these inequalities with
the triple layers gives precisely the displayed minimum.

\clearpage
\begin{table}[ht]
\centering
\caption{Optimal factors for $R$ at $d=1$. The entries are rounded
after summing the exact degree optima.}\label{tab:finite}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$&$s$&$B_s^R/n!$&$P_s^R/n!$&$V_s^R/n!$\\
\midrule
6&2&1.22222&1.22222&1.22222\\
12&5&9.15511&7.88752&4.34157\\
32&15&322.32&58.19&11.68\\
33&15&461.14&84.74&69.24\\
64&31&20\,078.64&240.67&23.45\\
65&31&25\,895.60&335.89&263.48\\
128&63&8\,785\,534.61&982.31&46.99\\
129&63&10\,512\,477.52&1\,340.45&1\,028.67\\
\bottomrule
\end{tabular}
\end{table}

For the parity column put $K_i(j)=[z^i](1+z)^{n-j}(1-z)^j$.
At a sign vector with $j$ negative entries the denominator has
coefficient $(1-i)K_i(j)$ in degree $i$, since every order-$i$
principal minor of $I-\J_n$ is $1-i$ for $i\ge1$. Here $D=\J_n-I$,
so $D^{\circ2}=D$. Since $x_i^2=1$ at every sign vector, the numerator
of $R$ reduces to $\det(I-z^2D)$. Let $a_{j,k}$ be the coefficient
of $z^k$ in the quotient at these signs. Sign inversion gives
\[
 W^J_{t,k}=2^{-n}\sum_{j=0}^n\binom nj K_{k-2t}(j)a_{j,k}.
\]
Indeed the sum over parity patterns of size $k-2t$ gives the factor
$K_{k-2t}(j)$. The optimal odd site can depend on the size.
For example, at $n=k=10$ it is $5$ for parity in $R$, whereas the
eventual optimum for $d=1$ uses site $1$.

For reproducibility, the layer masses can be obtained by absorbing
$z$ into the markers and using the rank-one determinant formula
\[
 F=\prod_i(1+x_i)^{-1}
 \left(1-\sum_i\frac{x_i}{1+x_i}\right)^{-1},\qquad
 R=F\sum_{S\subseteq[n]}(1-|S|)\prod_{i\in S}x_i^2.
\]
For fixed $q$ multiply the polynomials
$\sum_{j=0}^{q_i}(-1)^{q_i-j}\binom{q_i}j v^j/j!$ and apply
$v^j\mapsto j!$ linearly to recover the $F$ coefficient.
The numerator gives the corresponding shifts for $R$.
For repeat indicators one can instead restrict $j$ specified markers to
degree at most one, then set all markers to $z$. The result in degree
$k$ is $\sum_t W^T_{t,k}\binom{n-t}j/\binom nj$.
For $m=n-j$ let $d_m(z)=(1-(m-1)z)(1+z)^{m-1}$.
The restricted series for $R$ is
\[
 \frac{d_m(z^2)}{d_m(z)}
 \sum_{i=0}^j\frac{j!}{(j-i)!}(1-z)^{j-i}
 \left(\frac{z(1+z)}{1-(m-1)z}\right)^i .
\]
Indeed the numerator retains only the unrestricted markers.
The Schur complement on the $j$ chosen markers gives, for the
squarefree sum, the permanent of
$(1-z)I_j+z(1+z)\J_j/(1-(m-1)z)$ by \eqref{eq:sq} with the
effective diagonal included. Expanding that permanent proves the
formula. Binomial inversion then gives all $W^T_{t,k}$.

As a small check, for $n=6$ the mass of three doubles is
$\binom63(6+4-2)=160$, by taking $[x^2y^2z^2]$ in
$(1-x^2y^2-y^2z^2-z^2x^2-2x^2y^2z^2)/(1-xy-yz-zx-2xyz)$.
One double has mass at least $30(6!/2)(1-2/5)/6=1080$ by counting
single primitive walks. Hence $U_1\ge1080/3=360>U_3=160$,
so the finite optimum is $V_2^R=720+160=880$.

\section{Constraints from full counts in even dimensions}\label{app:full}
Suppose $n=2h\ge8$. In the notation of Section~\ref{sec:middle} put
$q_S=(-1)^{|S|}\det D^{\circ2}[S,S]$. By
Proposition~\ref{prop:information}, agreement of full counts for $R$
through $h-1$ sites is equivalent to
\begin{equation}\label{eq:both}
 \begin{gathered}
 \Delta p_S=0\quad (|S|\ne h),\qquad
 \Delta q_S=0\quad (|S|<h),\\
 \sum_{S\supset U,\ |S|=h}\Delta p_S
 =\sum_{S\supset U,\ |S|=h}\Delta q_S=0\quad (|U|=h-1).
 \end{gathered}
\end{equation}
Indeed the lower inclusion sums follow by adding the displayed sums.
For the numerator this uses the variables $x_i^2$ and stops at order $h$.

\begin{lemma}\label{lem:powers}
Under \eqref{eq:both}, $\Delta p_S\ne0$ if and only if
$\Delta q_S\ne0$ for each $|S|=h$.
\end{lemma}
\begin{proof}
We use a consequence of the characterization of principal minor
equivalence in \cite[Theorem 1.1 and Definition 2.10]{CGGR}.
For nonnegative matrices, equality of all corresponding principal
minors is preserved by any positive entrywise power.
To see the reduction to irreducible matrices, expand the determinant
in disjoint cycles. Induction on the size of the set recovers, for
each set, the total weight of simple directed cycles on exactly that
set, by subtracting the terms for its proper partitions. By
nonnegativity the two matrices have the same vertex sets supporting
a positive simple cycle. These generate the same strongly connected
components, since every positive arc within a component lies on such
a cycle. Arcs between components enter no principal minor.

On each irreducible block the cited theorem gives a sequence of
cut-transposes followed by diagonal similarity and possibly transposition.
A cut-transpose exchanges factors in rank-one off-diagonal blocks
and transposes one diagonal block. Applying $t\mapsto |t|^\alpha$,
$\alpha>0$, to each entry preserves these operations, since the map
is multiplicative and preserves the zero pattern. Applying the reciprocal
power gives the converse. Now restrict to $S$ and use the fact that
all proper principal minors agree both before and after squaring.
\end{proof}

\begin{proposition}\label{prop:obstruction}
Let $L$ and $E$ be arbitrary nonnegative zero-diagonal matrices of
sizes $4$ and $2h-4$. Split the four sites into two pairs $A,B$ and put
\[
 C=\begin{pmatrix}ap^{\mathsf T}\\bq^{\mathsf T}\end{pmatrix},
 \qquad D=\begin{pmatrix}L&C\\C^{\mathsf T}&E\end{pmatrix},
 \qquad D'=\begin{pmatrix}L^{\mathsf T}&C\\C^{\mathsf T}&E\end{pmatrix},
\]
where $a,b$ are positive two-vectors and $p,q$ are nonnegative columns.
If these matrices satisfy \eqref{eq:both}, their normalized permanents
agree.
\end{proposition}
\begin{proof}
If $\Delta P=0$, the result follows by inversion. Otherwise extend
$a,b$ by zero to $u,v$ as in Section~\ref{sec:fourblock}. By
\eqref{eq:couple},
\[
 \Delta P=-\Phi_L\Phi_E,\qquad
 \Phi_L=\mathcal A(L;u,v),\qquad \Phi_E=\mathcal A(E;q,p).
\]
The product is homogeneous of degree $h$ in disjoint sets of variables,
so each factor is homogeneous. Let $m=\deg\Phi_L\ge2$ and fix a
monomial $x^T$ with nonzero coefficient in $\Phi_E$. For any
$(m-1)$-set $W$ on the left, apply \eqref{eq:both} to $U=W\cup T$.
Only extensions by a left site contribute. Dividing by the common
right coefficient gives zero for the sum of coefficients of $\Phi_L$
over all $m$-sets containing $W$. All lower inclusion sums then vanish.
If $m>2$, the complement of each such $m$-set on the four sites
has size less than $m$. Inclusion--exclusion on this complement forces
every coefficient to vanish. Thus $m=2$.

Set $M=L[A,B]$, $H=L[B,A]^{\mathsf T}$. The coefficients
$a_i b_j(M_{ij}-H_{ij})$ form a two-by-two array with vanishing row
and column sums. They equal $2k\sigma_i\sigma_j$ for some $k\ne0$.
For each $i\in A,j\in B$, the coefficient indexed by $T\cup\{i,j\}$
in $\Delta P$ is nonzero. By Lemma~\ref{lem:powers}, the corresponding
difference after entrywise squaring is also nonzero. In particular,
the right factor still has a nonzero coefficient on $T$. Applying
\eqref{eq:both} with $U=T\cup\{i\}$ or $T\cup\{j\}$ gives zero row
and column sums for $a_i^2 b_j^2(M_{ij}^2-H_{ij}^2)$ as well, since
the left factor has no linear term. Dividing by the first array yields
\begin{equation}\label{eq:forced}
 M_{ij}=\frac{c+k\sigma_i\sigma_j}{a_i b_j},\qquad
 H_{ij}=\frac{c-k\sigma_i\sigma_j}{a_i b_j},\qquad c\ge |k|>0 .
\end{equation}
Suppose $a_1\ne a_2$ and $b_1\ne b_2$.
Write $t_{12},t_{21}$ for the two arcs within $A$. The two-edge
paths on $A\cup\{j\}$ give the cubic coefficient of $\Phi_L$,
\[
 0=(a_1/a_2-a_2/a_1)
       \big[c(t_{12}-t_{21})-k\sigma_j(t_{12}+t_{21})\big].
\]
Taking both signs forces both arcs to vanish. The same holds within
$B$. As in the proof of \eqref{eq:left}, the quartic coefficient is
\[
 -2\det(M)c\,(a_1/a_2-a_2/a_1)(b_1/b_2-b_2/b_1),
 \qquad \det M=\frac{4ck}{a_1a_2b_1b_2}.
\]
This is nonzero, a contradiction.

Suppose, for example, that $a_1=a_2$. Each set contributing to
\eqref{eq:middle} meets each pair once. Exchanging the two sites of
$A$ reverses the sign of $\Delta p_S$. On the complementary set the
exchange interchanges the two restricted matrices by \eqref{eq:forced},
so the coefficient of $F_DF_{D'}$ stays fixed. The sum cancels in pairs.
The case $b_1=b_2$ is identical.
\end{proof}

\paragraph{An eight-site example.}
In the matrix below, exchange $D_{ij}$ and $D_{ji}$ for every
$i\le6<j$ and leave all other entries unchanged to obtain $D'$.
\[
 D=\begin{pmatrix}
 0&1&2&1&2&3&1&2\\
 2&0&1&3&1&2&1&2\\
 1&2&0&2&3&1&1&2\\
 1&3&2&0&2&1&2&1\\
 2&1&3&1&0&2&2&1\\
 3&2&1&2&1&0&2&1\\
 1&1&1&1&1&1&0&1\\
 1&1&1&1&1&1&1&0
 \end{pmatrix}.
\]
Both normalized permanents are $800576$. The three-site full counts
for $R$ agree through degree eight, although $36$ of the $70$
order-four principal minors differ. For reproducibility, the following
finite checks use only integer arithmetic. For $a=1,2$ and each
nonempty $S$ of size at most $8/a$, compute
\[
 d_a(S)=\sum_{\pi\in\mathfrak S(S)}\operatorname{sgn}(\pi)
 \left[\left(\prod_{i\in S}D_{i,\pi(i)}\right)^a-
       \left(\prod_{i\in S}D'_{i,\pi(i)}\right)^a\right].
\]
For both powers the nonzero entries occur only at size four and
number $36$, with maximum absolute values $2,72$, respectively.
For each of the $56$ triples $U$, summing $d_a(U\cup\{i\})$ over the
five remaining sites gives zero for both powers. This verifies
\eqref{eq:both}. The permanent values follow by summing over all
$8!$ permutations after adding the identity. Thus recovering all
principal minors would demand strictly more information on this pair
than recovering the permanent.

\end{document}